\documentclass[11pt,a4paper]{amsart}
\usepackage[hmargin=26mm,vmargin=21mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A five-dimensional rounding scheme for the real Grothendieck constant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\tail}{\mathcal T}
\newcommand{\HH}{\mathcal H}
\newcommand{\AAp}{\mathcal A}
\newcommand{\iu}{\mathrm i}
\newcommand{\verify}{\texttt{verify\_rounding.py}}

\newcommand{\replay}{\texttt{replay\_grothendieck.py}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title[Five-dimensional rounding and the Grothendieck constant]{A five-dimensional rounding scheme for the real Grothendieck constant}
\date{22 December 2026}
\begin{document}
\begin{abstract}
We give a computer-assisted proof that the real Grothendieck constant satisfies
\[
   K_G < 1.77959778489.
\]
We combine a periodic variant of a five-variable sign function of Ren with a cubic change of the first correlation and a mixture of Gaussian hyperplane roundings. Our main task is to bound the sum of the moduli of the coefficients beyond degree $681$. A Laurent polynomial separates the two pairs of points on the unit circle at which different estimates are needed. We use a Hermite expansion for one part and contour integration for the other. We retain the cancellation between the computed part of the tail and the hyperplane corrections. Two implementations of the finite calculation, using different quadrature rules, accompany the proof.
\par We also study the asymptotic behaviour of the two parts of the tail. For the product of the cutoff with powers of the cubic we obtain an exact asymptotic formula by means of Krawtchouk polynomials. For the complementary part we prove a weighted summability estimate and an equivalent estimate for finite differences of the Hermite energies. The exponent is optimal even for odd signs of one variable. For periodic profiles at frequencies at least $\sqrt N$ we determine the limiting supremum of the normalised tail beyond degree $N$ and characterise the asymptotically extremising sequences. We obtain the sharp quadratic stability constant for the associated periodic Fourier inequality. For a fixed sign the normalised tail tends to zero, and this convergence can be almost arbitrarily slow.
\end{abstract}
\maketitle

\section{Introduction}
For a real matrix $B=(b_{ij})$ write
\[
  \beta(B)=\max_{\varepsilon_i,\delta_j\in\{-1,1\}}
     \Big|\sum_{i,j}b_{ij}\varepsilon_i\delta_j\Big|.
\]
We denote by $K_G$ the {\em real Grothendieck constant}, i.e., the least constant $K$ such that
\[
  \Big|\sum_{i,j} b_{ij}(u_i\mid v_j)\Big|\le K\beta(B)
\]
for all real matrices $B$ and all unit vectors $u_i,v_j$ in a real Hilbert space.
Grothendieck's inequality \cite{Gro} asserts that $K_G$ is finite. We refer to Pisier \cite{Pis} for the history of this inequality and its many equivalent formulations. Our purpose is to prove the following estimate.

\begin{theorem}\label{main}
We have $K_G<1.77959778489$.
\end{theorem}
In the companion paper \cite{Ne} we prove the lower bound $K_G> 1.77343656643021$.

To explain the idea behind the proof of Theorem \ref{main}, suppose that to the vectors $u_i,v_j$ we have associated random signs $\varepsilon_i,\delta_j$ in such a way that
\[
  \E\varepsilon_i\delta_j=H((u_i\mid v_j)),\qquad H(t)=c_1t+c_3t^3+c_5t^5+\cdots .
\]
If we could arrange that $H(t)=ct$ with $c>0$, we would obtain $K_G^{-1}\ge c$ simply by taking expectations. By an observation of Heilman, Jones and Malavolta \cite{HJM} we may allow the higher coefficients to be nonzero at a cost of $\sum_{m\ge3}|c_m|$ in this lower bound. The freedom this gives us is considerable. For example, a small positive coefficient of degree three may be cancelled by mixing the rounding with a rounding of the third tensor powers, with a change of sign on one side. This changes other coefficients as well. In Section~\ref{scheme} we show how to choose the tensor powers and their weights so as to obtain a net gain.

There is a second use of tensor powers in the proof. The rounding we start with has a Hermite expansion whose squared coefficients are multiplied by powers of the polynomial $P(z)=pz-qz^3$, with $p,q>0$ and $p+q=1$, and of $-z$. The sum of the absolute values of the coefficients of \emph{every} power of $P$ equals one. This makes it difficult to control the error of truncating the series. On the other hand, $|P(z)|=1$ on the unit circle only at $z=\pm\iu$. The other four Gaussian correlations are equal to $-z$ and the obstruction to continuing their densities occurs at $z=\pm1$. These two exceptional sets are disjoint. A partial sum of a binomial expansion separates them and enables us to use a different estimate near each of them.

The two estimates are of some interest in their own right. We denote the binomial sum by $\chi$. For the binomial sum with parameters $1\le k\le K$ we put $s=K-k+1$. Then $\chi$ vanishes to order $2s$ at $\pm\iu$ and $\norm{\chi P^a}_{\rm A}\sim c\,a^{-s}$ as $a\to\infty$, where $\norm{\cdot}_{\rm A}$ denotes the sum of the moduli of the coefficients. In Proposition~\ref{filtered} we compute $c>0$ by means of a classical limit for Krawtchouk polynomials.

For the other part of the expansion we may allow any number $d\ge1$ of auxiliary variables and any measurable $F\colon\R^{1+d}\to[-1,1]$. Let $\HH_{F,P}(t)$ be the expectation of the product of two copies of $F$ evaluated at standard Gaussian vectors with independent Gaussian coordinate pairs of correlations $P(t),-t,\ldots,-t$. The complementary sum $1-\chi$ vanishes to order $2k$ at $\pm1$. If $c_m$ are the Laurent coefficients of $(1-\chi)\HH_{F,P}$, we prove that $\sum_m(1+|m|)^k|c_m|$ is bounded independently of $F$ for fixed $P,d,K,k$. This estimate has an equivalent formulation involving only the Hermite expansion of a function $f$ on $\R^d$. Writing $e_m(f)$ for the squared $L^2$-norm of its projection onto the $m$th Gaussian chaos, we have
\[
 \sup_{|f|\le1}\sum_{m\ge0}(1+m)^k\big|(\Delta_2^{2k}e(f))_m\big|<\infty,
 \qquad (\Delta_2 e)_m=e_m-e_{m-2},
\]
where $e_m=0$ for $m<0$. We have found no earlier statement of this estimate. Proposition~\ref{prop:energies} explains why it suffices to study differences within each of the two parity classes.

It follows that $N^k\sum_{m>N}|c_m|$ tends to zero for each fixed $F$. The convergence fails to be uniform even for odd signs of a single auxiliary variable. To see where the large tails occur, consider the functions $x\mapsto g(\sqrt t\,x)$, with $g$ real, $2\pi$-periodic and bounded in modulus by one. For $t\ge N$ we obtain an asymptotic formula uniform in both $g$ and $t$. The largest limiting value is attained by the square wave $g(x)=\sgn\sin x$, or any translate, provided $t/N\to1$ and $(t-N)/\sqrt N\to\infty$. The latter condition is essential. For $t=N$ only half of the limiting contribution of the first harmonic lies above the cutoff. The binomial differences in the first estimate have their counterpart in differences of Poisson probabilities in the second. Proposition~\ref{periodicmax} gives a sharp estimate of the squared $L^1$-distance to the translates of the square wave in terms of the deficit in a weighted sum of squared Fourier coefficients. The best constant is determined by the square wave of twice the frequency. This last result holds also for nonintegral exponents. We do not know the optimal constant for unrestricted signs.

There is a different question about a single fixed function. Given any positive sequence $\epsilon_N$ tending to zero, there is a single odd sign for which $N^k\sum_{m>N}|c_m|$ fails to be $O(\epsilon_N)$. This is the content of Corollary~\ref{cor:slow}.

\subsection*{Related work}
Krivine \cite{Kri} proved that $K_G\le\pi/(2\log(1+\sqrt2))=1.782213\ldots$.
Braverman, Makarychev, Makarychev and Naor \cite{BMMN} proved that the inequality is strict by perturbing a Gaussian half-space in two dimensions. Naor and Regev \cite{NR} proved that Krivine schemes of sufficiently large dimension give arbitrarily good bounds. In particular, the question of obtaining good numerical estimates can be studied within the class of Gaussian roundings.

Explicit improvements in 2026 include those of Heilman \cite{Hei}, Li et al.~\cite{Li}, Saha et al.~\cite{Saha}, Song and Yue \cite{SY} and Peng \cite{Peng1}. In particular, Saha et al.~\cite[Section~4]{Saha} choose a polynomial change of correlation to make the third and fifth coefficients small before estimating the inverse function. We shall also consider these two degrees in Section~\ref{scheme}, working directly with the coefficients of a convex combination. Two subsequent papers are particularly relevant here. Heilman, Jones and Malavolta \cite[Theorems~2.2 and 4.2]{HJM} give a variational characterisation of $K_G^{-1}$ and obtain $K_G<1.779893$. Their construction already uses a distinguished Gaussian coordinate, a sum of functions of auxiliary coordinates with reversed correlations, and a mixture with hyperplane roundings applied to direct sums of tensor powers. See in particular \cite[Section~4.2 and Table~1]{HJM}.

Peng \cite[Theorem~1.1]{Peng} proves $K_G<1.77987164$ using a construction he attributes to Junyu Ren \cite{Ren}. The underlying sign function has the form
\[
             \sgn\bigg(w+U\bigg(\sum_{\ell=1}^4 B(x_\ell)\bigg)\bigg),
\]
where $B$ and $U$ are linear functions with trigonometric perturbations. Ren reported the smaller numerical value $1.779754412112$ with a different tail estimate. We distinguish that report from the bound proved in \cite{Peng}. The separation of the four variables by Fourier expansion, the frequency shifts coming from the perturbation of the sum, and the fourth power in the formula for the Hermite coefficients all occur in \cite[Sections~2 and 4]{Peng}.

Our choice is to make the \emph{sign function itself} periodic in the distinguished variable. We use a polynomial of degree $67$ on a compact interval for each of the four summands and a trigonometric perturbation of their sum. The Fourier expansion in the distinguished variable is then a discrete sum. It gives access both to individual Hermite coefficients and to the sums of their squares over all degrees in the four remaining variables. We use a single cubic for the distinguished correlation and $67$ additional hyperplane roundings. The resulting bound depends on the cancellation between these roundings and on the estimate for the tail of the scalar power series.

\subsection*{Recent numerical bounds}
The table for Problem~10a in \cite{table} records a rapid succession of further improvements. We give the figures as reported on 21 December 2026. Uyar \cite{Uyar} improves the estimate for the tail of the Ren--Peng construction. Du changes the functions in that construction, Gu adds a random stopping rule, and Wright increases the cutoff in the calculation of the coefficients. The two entries of 17 December refine the stopping rule. In the last entry Tiruviluamala \cite{Tir} retains Du's kernel and the calculation through degree $2403$, using a convex combination with no continuation round. The references for these computations, including the individual versions of the certificates, are collected in \cite{table} and in the accompanying literature survey.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
December 2026 & Source & Reported upper bound\\
\midrule
5 & A.~Uyar & $1.779706143292$\\
12 & G.~Du & $1.77966891$\\
14 & A.~Gu & $1.77966856$\\
16 & D.~Wright & $1.77966652$\\
17 & N.~Tiruviluamala & $1.7796664913$\\
17 & D.~Wright & $1.77966648909160$\\
18 & N.~Tiruviluamala & $1.7796664745$\\
\bottomrule
\end{tabular}
\end{center}

Two further observations of Uyar are pertinent. For the fixed Ren--Peng rounding, the linear coefficient alone precludes an upper bound smaller than $1.77966027$ by this method \cite[Section~5.1]{Uyar}. Thus improving the tail estimate alone for that rounding would not suffice for Theorem~\ref{main}. Uyar also reports a different, exploratory mixture giving $1.779600$ through degree $37$ and $1.779628$ through degree $155$ \cite[Remark~4.1]{Uyar}. These are numerical estimates with the tail omitted and the quadrature errors uncertified.

On the lower bound side, Saha et al.~\cite{Saha} obtained $6\pi/11$ and Heilman, Jones and Malavolta \cite[Theorem~4.1]{HJM} obtained $1.773$. Subsequent lower bounds reported by Uyar, Gu and Kawane are $1.77321150574$, $1.77325029862512$ and $250000000000/140983471389>1.77325751406846$, respectively \cite{Uyar,table,Kaw}. Both the last upper bound in the table and Kawane's lower bound were listed as awaiting independent verification. We have not independently verified these external computations. None of their numerical estimates is used in the proof.

\subsection*{Organisation of the proof}
Section~\ref{rounding} recalls the coefficient inequality, with the normalisation $H(t)=\E\varepsilon_i\delta_j$. For comparisons with estimates using $(\pi/2)H$, all the coefficients, including the error terms, must be multiplied by $\pi/2$. Section~\ref{scheme} describes the construction. In Section~\ref{local} we first consider an arbitrary number of auxiliary coordinates. Section~\ref{tailbounds} gives the two optimal exponents and the explicit tail estimates needed for Theorem~\ref{main}. Section~\ref{finite} reduces the theorem to the calculation of two finite arrays with a prescribed accuracy. Here we retain the signs of the coefficients of the $67$ hyperplane roundings through degree $12287$. Even beyond degree $681$, we retain the cancellation between these corrections and the computed part of the filtered principal term. The calculation of the two arrays is justified in Section~\ref{sec:verify-hermite} and repeated by a different method in Appendix~\ref{second}. Appendix~\ref{data} contains all the parameters.
A reader interested first in the numerical bound may pass from the definition of the cutoff in \eqref{cut} to the paragraph \emph{Choice of the parameters} towards the end of Section~\ref{tailbounds}. Indeed, we shall estimate both parts of the tail directly for the chosen parameters. The asymptotic results explain the choice of the cutoff and the limitations of estimates uniform in the sign.

\section{Rounding functions and tensor powers}\label{rounding}
Suppose that, for every two finite families of unit vectors, we can construct random signs satisfying
\[
 \E\varepsilon_i\delta_j=H((u_i\mid v_j)),\qquad
 H(t)=\sum_{m\ge1}c_m t^m,\qquad \sum_{m\ge1}|c_m|<\infty .
\]
We call $H$ a rounding function. We shall use the inequality
\begin{equation}\label{variational}
                  K_G^{-1}\ge c_1-\sum_{m\ge2}|c_m|.
\end{equation}
It is important that all the signs for the two families of vectors be defined on a common probability space.
For a fixed matrix $B$, let $V(B)$ be the supremum of the absolute value of the vector pairing in the definition of $K_G$. This number is finite, being at most $\sum_{i,j}|b_{ij}|$. Write $t_{ij}=(u_i\mid v_j)$ and $T_m=\sum_{i,j}b_{ij}t_{ij}^m$. Absolute convergence allows us to write
\[
 c_1 T_1=\E\sum_{i,j}b_{ij}\varepsilon_i\delta_j-\sum_{m\ge2}c_m T_m .
\]
The expectation has modulus at most $\beta(B)$. Moreover, $t_{ij}^m=(u_i^{\otimes m}\mid v_j^{\otimes m})$, so that $|T_m|\le V(B)$, since the tensor powers are still unit vectors. We obtain
\[
 |c_1|\Big|\sum_{i,j}b_{ij}(u_i\mid v_j)\Big|\le\beta(B)+V(B)\sum_{m\ge2}|c_m|.
\]
Taking the supremum on the left gives $(|c_1|-\sum_{m\ge2}|c_m|)V(B)\le\beta(B)$. A positive lower bound for $c_1-\sum_{m\ge2}|c_m|$ thus gives a universal constant directly. If this difference is nonpositive, \eqref{variational} is automatic. This is the implication of \cite[Lemma~2.1]{HJM} that we need.
We shall write $W(H)=c_1-\sum_{m\ge2}|c_m|$. In using \eqref{variational} for a convex combination we first add the signed coefficients in each degree and only then take absolute values.
In fact, for rounding functions $H_\nu$ and probability weights $w_\nu$, the gain over the average of their individual bounds is exactly
\[
 W\Big(\sum_\nu w_\nu H_\nu\Big)-\sum_\nu w_\nu W(H_\nu)
 =\sum_{m\ge2}\Big(\sum_\nu w_\nu |c_{\nu m}|-\Big|\sum_\nu w_\nu c_{\nu m}\Big|\Big),
\]
where $c_{\nu m}=[z^m]H_\nu$. Every summand is nonnegative. It is the cancellation within a fixed degree which makes mixing useful.

We may restrict attention to the finite-dimensional span of the given vectors. For a Laurent series $f$ put $\norm f_{\rm A}=\sum_{m\in\mathbb Z}|\coef{m}f|$. If $P(t)=\sum_{m\ge1}p_m t^m$ is a real polynomial with $\norm P_{\rm A}\le1$, we can realise $P((u\mid v))$ as an inner product of unit vectors. In fact, the vectors
\[
      \bigoplus_m\sqrt{|p_m|}\,u^{\otimes m},
      \qquad
      \bigoplus_m\sgn(p_m)\sqrt{|p_m|}\,v^{\otimes m}
\]
have the required inner product. We complete their norms to one by using two additional mutually orthogonal directions. A common standard Gaussian vector in the resulting finite-dimensional space gives a pair of standard Gaussian random variables of correlation $P((u\mid v))$. Taking their signs gives the rounding function
\[
                    \AAp_P(t)=\frac{2}{\pi}\arcsin P(t).
\]
Indeed, if the angle between two unit vectors is $\theta$, the signs of their scalar products with a standard Gaussian vector differ with probability $\theta/\pi$, by rotational invariance in their span. This also holds for $\theta=0,\pi$. Hence the expected product of the signs is $1-2\theta/\pi=(2/\pi)\arcsin(\cos\theta)$.
In this construction the two extra components have length $(1-\norm P_{\rm A})^{1/2}$ and are orthogonal to the tensor sum as well as to each other. Thus even when $\norm P_{\rm A}<1$ the input to the sign on either side has variance exactly one. This detail will be needed for three of the polynomials in Table~\ref{arcs}.

In Krivine's construction \cite{Kri}, one takes two families of unit vectors with inner products $\sin(at)$, where $t$ is the original inner product. The Gaussian sign identity then gives $H(t)=2at/\pi$. The sum of the moduli of the coefficients of $\sin(at)$ is $\sinh a$. Precisely this sum occurs as the squared norm in the Hilbert direct sum of tensor powers. For an infinite series we need only take the Gaussian vector in the span of the finitely many transformed vectors. The value $a=\log(1+\sqrt2)$ makes it equal to one. In \eqref{variational} we can afford nonlinear terms, provided their cost is small in comparison with the increase of $c_1$.

\section{A periodic rounding on five coordinates}\label{scheme}
We now specify the principal rounding function. Put $A=73/10$, $L=24$, $\omega=\pi/L$, and let $T_j$ denote the $j$th Chebyshev polynomial of the first kind. With the coefficients in Table~\ref{params} put
\[
 r(Ay)=\sum_{j=0}^{33}\rho_j T_{2j+1}(y),\qquad
 S(x)=\sum_{\ell=1}^4 r(x_\ell),\qquad
 \Delta(s)=\sum_{h=1}^9\beta_h\sin(6h\omega s).
\]
For $w\in\R$ and $x\in\R^4$ let
\begin{equation}\label{sign}
 F(w,x)=\mathbf1_{[-A,A]^4}(x)\,
       \sgn\sin\big(\omega(w+S(x)+\Delta(S(x)))\big).
\end{equation}
We take $\sgn(0)=0$. Whenever this function takes the value zero we use an independent fair sign. The extra signs are independent on the two sides, so their conditional expectations give exactly the function in \eqref{sign}.

Fix the polynomial
\begin{equation}\label{p}
                     P(t)=0.905349t-0.094651t^3.
\end{equation}
Let $(W,W')$ and $(X_\ell,X'_\ell)$, $1\le\ell\le4$, be five independent jointly Gaussian pairs with standard Gaussian marginals. Singular covariance matrices are allowed. We prescribe the correlations $P(t)$ for the first pair and $-t$ for each of the other four. Writing $X=(X_\ell)_{\ell=1}^4$ and similarly for $X'$, we set
\[
                    \HH(t)=\E F(W,X)F(W',X').
\]
We shall realise all these pairs simultaneously for $t=(u_i\mid v_j)$. Our rounding function is
\begin{equation}\label{mixture}
 H(t)=\lambda\HH(t)+\sum_{\nu=1}^{67}\lambda_\nu\AAp_{P_\nu}(t),
                 \qquad \lambda=0.999608191699723 .
\end{equation}
The remaining weights and the odd polynomials $P_\nu$, each satisfying $\norm{P_\nu}_{\rm A}\le1$, are given in Table~\ref{arcs}. All the weights are positive and their sum, including $\lambda$, is one. The choice of component is made once for the entire matrix.
To make the joint construction explicit, let $\widetilde u_i,\widetilde v_j$ be the two transformed families for $P$. Take a standard Gaussian $G_0$ in their span and independent standard Gaussians $G_1,\ldots,G_4$ in the original span. In the principal component we use the arguments
\[
 \big((G_0\mid\widetilde u_i),((G_\ell\mid u_i))_{\ell=1}^4\big),
 \qquad
 \big((G_0\mid\widetilde v_j),(-(G_\ell\mid v_j))_{\ell=1}^4\big).
\]
Each index uses the same five Gaussian vectors. Taking the conditional expectation over the auxiliary fair signs gives the product of the two values of $F$. Integration over the Gaussian vectors now gives $\HH(t)$, and averaging over the choice of component gives \eqref{mixture}.

\subsection*{Where the tensor powers enter}
Let $h_n$ be the probabilists' Hermite polynomial of degree $n$ divided by $\sqrt{n!}$, and write $h_\alpha(x)=\prod_{\ell=1}^4 h_{\alpha_\ell}(x_\ell)$. Put
\begin{equation}\label{energies}
 C(a,b)=\sum_{|\alpha|=b}\big(\E F(W,X)h_a(W)h_\alpha(X)\big)^2,\qquad
 M(a)=\sum_{b\ge0}C(a,b).
\end{equation}
For a jointly Gaussian pair $(U,V)$ with standard marginals and correlation $s$, we have
\[
 \E\big(e^{uU-u^2/2} e^{vV-v^2/2}\big)=e^{suv}.
\]
Comparison of coefficients gives $\E h_j(U)h_k(V)=\mathbf1_{\{j=k\}}s^j$. We may approximate $F$ in Gaussian $L^2$ by finite Hermite expansions in both factors of its correlation. Cauchy--Schwarz bounds the error independently of the correlations, including their endpoints. We obtain
\begin{equation}\label{hermite}
                \HH(z)=\sum_{a,b\ge0} C(a,b)P(z)^a(-z)^b.
\end{equation}
The series converges absolutely in coefficient norm since $\sum_{a,b}C(a,b)=\E|F|^2\le1$. The same convergence holds for $\AAp_{P_\nu}$ by the positivity of the coefficients of $\arcsin$ and $\arcsin(1)=\pi/2$. The functions $\HH$ and $\AAp_{P_\nu}$ are odd. Indeed, $F$ is odd under simultaneous reflection of its arguments, so $C(a,b)=0$ if $a+b$ is even.
For later use, write $F_D$ for the orthogonal projection of $F$ onto the polynomials of total degree at most $D$. Replacing $F$ by $F_D$ in the two factors changes the expectation by at most
\[
 \norm{F-F_D}_2(\norm F_2+\norm{F_D}_2).
\]
For $F_D$ the covariance of two basis vectors vanishes unless both indices $a,\alpha$ agree. In that case it is $P(t)^a(-t)^{|\alpha|}$. This proves the identity on the real interval upon letting $D\to\infty$. For the coefficient norm the estimate is
\[
 \sum_{a,b} C(a,b)\norm{P^a(-z)^b}_{\rm A}
 \le\sum_{a,b} C(a,b)\norm P_{\rm A}^a\le1,
\]
by convolution of absolutely summable sequences. In particular we may collect terms of like degree without first choosing a truncation.

As in the construction of Ren and Peng \cite{Ren,Peng}, there are two reasons for using the sum in \eqref{sign}. First, after expansion in the $W$ variable, a Fourier mode of the sum $S$ is a product of four one-variable functions. Grouping by total degree then amounts to raising a polynomial to its fourth power. Secondly, the perturbation $\Delta$ introduces interactions between the four variables while retaining this computation. In fact, writing $s_j=(2j+1)\omega$, we have
\[
 e^{\iu s_j(S+\Delta(S))}
 =e^{\iu s_j S}
  \exp\bigg(\frac{s_j}{2}\sum_{h=1}^9\beta_h
             (e^{6\iu h\omega S}-e^{-6\iu h\omega S})\bigg).
\]
Each term after Taylor expansion is again a Fourier mode of $S$. We shall use this observation to compute both arrays in \eqref{energies}, including the sum over \emph{all} $b$ in $M(a)$.

\subsection*{Cancelling two coefficients}
The following calculation illustrates how a small change of the rounding can be useful. Write $b_m=\coef m\HH$. With $p=0.905349$ and $q=1-p$ we have, for example,
\[
 b_1=pC(1,0)-C(0,1),\quad
 b_3=p^3C(3,0)-p^2C(2,1)+pC(1,2)-C(0,3)-qC(1,0).
\]
More generally, $P(z)^a(-z)^b$ has a term of degree $m$ only when $m=a+b+2j$ for some $0\le j\le a$. The contribution of this term is $(-1)^{b+j}\binom aj p^{a-j}q^j C(a,b)$. This formula separates the signs coming from the two groups of coordinates.
For our choice of $F$, the calculation in Section~\ref{finite} gives
\[
 0.562114<b_1<0.562115,\quad
 0.0001662<b_3<0.0001666,\quad
 -0.0000183<b_5<-0.0000182 .
\]
Put $d=b_3-b_5$, $u=b_3/d$ and $Q(z)=-uz^3+(1-u)z^5$. As $0<u<1$, this polynomial can be realised using just the third and fifth tensor powers. The first nonlinear term of $\arcsin Q-Q$ has degree nine. Hence
\[
           (1-\tau)\HH+\tau\AAp_Q,\quad \tau=\frac{\pi d}{2+\pi d},
\]
has zero coefficients of degrees three and five. In fact, the two coefficients of $\AAp_Q$ are $-2b_3/(\pi d)$ and $-2b_5/(\pi d)$, respectively. We have removed a contribution $d$ to the sum of absolute values at the expense of a decrease $\tau b_1<0.884d$ in the linear coefficient.
Indeed, the common factor multiplying $b_3$ and $b_5$ in the mixture is $1-\tau-2\tau/(\pi d)=0$, whereas $\tau b_1/d<\pi b_1/2<0.884$.

This calculation concerns only the coefficients through degree five. There is a price to be paid in the higher degrees, starting at degree nine. To decide whether a correction is useful we therefore have to take many more coefficients into account. It is also advantageous to use several corrections, since their contributions to the higher degrees may cancel.

\subsection*{Choosing the correction terms}
The direct sum of tensor powers gives a simple way of looking for corrections. With $f_\nu$ running through a finite list of candidate rounding functions, let $a_{\nu m}=[z^m]f_\nu$. For a cutoff $N$ we maximise
\[
 \sum_\nu w_\nu a_{\nu1}-\sum_{m=2}^N e_m,\qquad
 -e_m\le\sum_\nu w_\nu a_{\nu m}\le e_m,\quad
 w_\nu\ge0,\quad\sum_\nu w_\nu=1 .
\]
For fixed functions this is a linear programme. To see the dual bound, take $d_1=1$ and $|d_m|\le1$ for $2\le m\le N$. With $a_m=\sum_\nu w_\nu a_{\nu m}$ we have $-e_m\le d_m a_m$, so
\[
 a_1-\sum_{m=2}^N e_m\le\sum_\nu w_\nu\sum_{m=1}^N d_m a_{\nu m}
 \le\max_\nu\sum_{m=1}^N d_m a_{\nu m}.
\]
Searching for polynomials $Q$ for which $\sum_{m=1}^N d_m[z^m]\AAp_Q$ is large suggests additional candidates. To vary the coefficients of $Q$ we can use
\[
              \frac{\partial}{\partial q_j}\AAp_Q(z)
                  =\frac{2z^j}{\pi\sqrt{1-Q(z)^2}}.
\]
To vary the parameters $\theta=(\rho,\beta)$ in \eqref{sign}, we also used a linear programme. If $w$ is the current choice of weights, we replace the coefficient of degree $m$ in the objective and constraints by
\[
  \sum_\nu \mu_\nu a_{\nu m}(\theta)
    +\sum_j \eta_j\sum_\nu w_\nu\partial_{\theta_j}a_{\nu m}(\theta).
\]
Here the new weights $\mu_\nu$ range over the probability simplex and the increments $\eta_j$ over a small box about the origin. We test the proposed change by solving the original linear programme at $\theta+\eta$, adjusting the box according to the actual gain. The verification uses only the final rational parameters. It requires no assertion of optimality of the linear programme or of the rounding function.

In the search for the mixture we kept the coefficients of the hyperplane roundings through degree $12287$. For the principal term we entered zero beyond degree $681$ and subtracted a fixed multiple of its weight to allow for its tail. In the proof we shall estimate this tail afresh, using a larger set of Hermite coefficients. Having solved the linear programme, we used its dual variables to vary the correction polynomials by the derivative formula above. We adjoined promising polynomials, recomputed their coefficients and solved the enlarged programme. We repeated this procedure, discarding unused terms. Finally we rounded the weights of the corrections to multiples of $10^{-15}$ and assigned the remaining mass to the principal term.

For the resulting mixture the sum of the moduli of the coefficients of degrees $3$ through $31$ is less than $3.1\cdot10^{-11}$. The improvement in \eqref{variational} can be quantified. Even on discarding all the terms of degree greater than $681$ we have
\[
        b_1-\sum_{m=2}^{681}|b_m|<0.561863018<1/1.779793.
\]
Thus applying \eqref{variational} to $\HH$ alone would give a bound larger than $1.779793$. The small correction in \eqref{mixture} reduces the linear coefficient, but the reduction in the sum of the absolute values of the other coefficients more than compensates for this loss.

\section{Where the high coefficients occur}\label{local}

For a Laurent series $f$ with absolutely summable coefficients we put $\tail_N(f)=\sum_{m>N}|\coef m f|$. A difficulty in estimating $\tail_N(\HH)$ from \eqref{hermite} is that the sum of the $C(a,b)$ outside the triangle $a+b\le N$ may be relatively large. We first show that, up to an exponentially small error, only the terms with small $a$ and large $b$ need be considered. These may include terms with $a+b\le N$, since $P^a$ may have degree greater than $a$.

Let $d\ge1$ and let $F\colon\R^{1+d}\to[-1,1]$ be measurable. Let $P$ be a real polynomial of degree $D\ge1$ with $P(0)=0$ and $\norm P_{\rm A}\le1$. With the evident change in the number of variables, define $C_F(a,b)$ by \eqref{energies} and $\HH_{F,P}$ by \eqref{hermite}. For $|\Re w|<1$ put
\[
 G(w)=\left(\frac{|1-w^2|}{1-(\Re w)^2}\right)^{1/2}.
\]
\begin{theorem}\label{localthm}
Suppose $R>1$ and $|\Re P(z)|<1$ for $|z|\le R$. Put $M_R=\max_{|z|=R} G(P(z))$. For every integer $N\ge1$ and every integer $1\le J\le N+1$ we have
\begin{equation}\label{blocktail}
 \tail_N(\HH_{F,P})\le
 \sum_{\substack{0\le a<J,\ b>N-J+1\\Da+b>N}} C_F(a,b)
       +\frac{M_R R^{-J}}{1-R^{-1}} .
\end{equation}
The factor one in front of the sum is optimal as a uniform constant in $N,J,F$, even for $d=1$ and odd signs $F$.
\end{theorem}

\begin{proof}
We denote by $\gamma_d$ the standard Gaussian measure on $\R^d$. For almost all $u\in\R$ the vectors
\[
  v_b(u)=\left(\int_{\R^d} F(u,x)h_\alpha(x)\dd\gamma_d(x)\right)_{|\alpha|=b}
  \quad\hbox{satisfy}\quad
  \sum_{b\ge0}\norm{v_b(u)}^2\le1
\]
by Parseval's identity. Let $\mu_w$ be the law of a standard Gaussian pair with correlation $w$, initially for $-1<w<1$. For real $-1<z<1$ the Hermite identity gives
\[
  H_b(z):=\sum_{a\ge0}C_F(a,b)P(z)^a
       =\int_{\R^2} (v_b(u)\mid v_b(u'))\dd\mu_{P(z)}(u,u').
\]

In the coordinates $(u\pm u')/\sqrt 2$ the two variances are $1\pm w$. For a complex variance $v$ with $\Re v>0$ the density $(2\pi v)^{-1/2}\exp(-x^2/(2v))$, with the square root positive on the positive half-line, has $L^1(\R)$-norm $(|v|/\Re v)^{1/2}$. The product of the two densities thus defines a complex measure $\mu_w$ of total variation $G(w)$ throughout the strip $|\Re w|<1$. On compact subsets of this strip the product is dominated by an integrable Gaussian. The integral defining $H_b$ is therefore holomorphic in a neighbourhood of $|z|\le R$. This is the Gaussian continuation argument used in \cite[Appendix~C.4]{HJM}.
For the norm calculation, $\Re(1/v)=\Re v/|v|^2$. Integrating the modulus of the density gives
\[
 \frac{1}{\sqrt{2\pi|v|}}\int_{\R}e^{-x^2\Re v/(2|v|^2)}\dd x
 =\sqrt{\frac{|v|}{\Re v}} .
\]
With $v=1+w$ and $v=1-w$ the product of these two numbers is $G(w)$. The real orthogonal change of coordinates used above has Jacobian of modulus one.

It is important to sum in $b$ before estimating the integrals. By Cauchy--Schwarz we have $\sum_b|(v_b(u)\mid v_b(u'))|\le1$ for almost all $(u,u')$. Consequently $\sum_b|H_b(z)|\le G(P(z))$. Cauchy's formula on $|z|=R$ now gives
\[
 \sum_{b\ge0}|\coef m H_b|
 \le\frac{R^{-m}}{2\pi}\int_0^{2\pi}\sum_{b\ge0}|H_b(Re^{\iu\theta})|\dd\theta
 \le M_R R^{-m}\qquad(m\ge0).
\]
In particular the bound involves just one factor $M_R$, independently of the number of transverse degrees retained. Indeed, the nonnegative majorant permits the interchange of the sum and the integral by Tonelli's theorem.
Since $\HH_{F,P}(z)=\sum_{b\ge0}(-z)^b H_b(z)$ for $|z|<1$, the terms with $m\ge J$ together contribute at most the last term of \eqref{blocktail}. For $m<J$ a term can contribute only if $m+b>N$ and $a\le m\le Da$. Its indices therefore occur in the sum in \eqref{blocktail}. For fixed $a,b$ the sum of the absolute values over these $m$ is at most $C_F(a,b)\norm{P^a}_{\rm A}\le C_F(a,b)$. This proves the estimate.

For optimality let $d=1$ and $F(u,x)=\sgn\sin(sx)$, $s>0$. Only $a=0$ occurs. The sum in \eqref{blocktail} and the left hand side are both $\sum_{b>N}C_F(0,b)$. By Parseval the full sum is one. Each fixed Hermite coefficient tends to zero as $s\to\infty$. Indeed the integral of $\sgn\sin(sx)$ over a bounded interval is $O(1/s)$ by periodicity and mean zero. Approximation of $h_b\varphi$ in $L^1(\R)$ by step functions on bounded intervals gives the assertion, with $\varphi$ the standard Gaussian density. Thus the tail tends to one for fixed $N$. Taking $J=N$ and subsequently letting $N\to\infty$ proves the assertion.
\end{proof}

For $0<t<1$, taking $J=\lceil tN\rceil$ leaves only the indices $a<tN$, $b>(1-t)N$, apart from the exponentially small term. The estimate is independent of the number of auxiliary coordinates. In particular we have obtained it without continuing any of their $d$ Gaussian densities.

\subsection*{The limitation of this estimate}
We return to \eqref{sign} and \eqref{p}. For $N=681$ the right hand side of \eqref{blocktail} exceeds $3.41\cdot10^{-6}$ for every admissible $J,R$. To see this, denote its first term by $E_J$. The two restrictions on $b$ amount to $b>\max\{682-J,681-3a\}$. Consequently, on putting
\[
 \widehat E_J=\sum_{a=0}^{J-1}\bigg(\widehat M(a)-
 \sum_{b=0}^{\max\{682-J,681-3a\}}\widehat C(a,b)\bigg),
\]
we have $|E_J-\widehat E_J|<2\cdot10^{-9}$ by \eqref{eq:verified-CM}. All the required entries are available, since $a<J$ implies $\max\{682-J,681-3a\}\le681-a$.
To see the last inequality, $a\le J-1$ gives $682-J\le681-a$, and $681-3a\le681-a$ is automatic. The error in the difference of the two finite sums is at most the sum of the absolute errors of the two arrays, since no entry occurs more than once.

At $z=1.28e^{\iu\theta}$ with $\cos\theta=17/20$ we have $\Re P(z)>1.003$. Thus $R<1.28$ and, since $M_R\ge1$, the second term of \eqref{blocktail} exceeds $B_J=1.28^{-J}/(1-1/1.28)$. Now $E_J$ is nondecreasing and $B_J$ is decreasing. On an interval $l\le J\le h$ we may therefore use $\max\{0,\widehat E_l-2\cdot10^{-9}\}+B_h$ as a lower bound. The following entries are obtained by integer arithmetic, with $B_\infty=0$ and the trivial estimate $E_1\ge0$ in the first row.
\begin{center}
\small
\begin{tabular}{@{}crr@{}}
\toprule
Range of $J$ & $2^{60}\widehat E_l$ used & Lower bound in units of $10^{-6}$\\
\midrule
$1$--$57$ & --- & $3.540$\\
$58$--$61$ & $2837246741883$ & $3.777$\\
$62$--$65$ & $3425758993754$ & $3.460$\\
$66$--$682$ & $4059975063938$ & $3.519$\\
\bottomrule
\end{tabular}
\end{center}
Thus this general estimate would cost more than the entire sum of the nonlinear coefficients of the mixture through degree $681$. To do better we shall retain some of the cancellation within each row of the Hermite expansion.

\section{A binomial cutoff for the coefficient tail}\label{tailbounds}
Our aim is to estimate $\tail_N(\HH)$ for $N=681$. Estimating the terms in \eqref{hermite} separately would be costly. Indeed, for $P$ as in \eqref{p} we have $\norm{P^a}_{\rm A}=1$ for every $a$. The equality holds because all terms contributing to a fixed power of $z$ have the same sign. Multiplication by a suitable polynomial changes this. Already for $p,q>0$, $p+q=1$, we have
\[
 \tfrac12(1+z^2)(pz-qz^3)=\tfrac12\big(pz+(p-q)z^3-qz^5\big),
\]
whose coefficient norm is $\max\{p,q\}$.

For $z\ne0$ we put
\[
 X_0(z)=\tfrac14(z+z^{-1})^2,\qquad
 Y_0(z)=-\tfrac14(z-z^{-1})^2,\qquad X_0(z)+Y_0(z)=1.
\]
For integers $1\le k\le K$ we use the tensor power $(X_0,Y_0)^{\otimes K}$, summing over the words that contain fewer than $k$ occurrences of the second letter. This gives
\begin{equation}\label{cut}
 \chi(z)=\sum_{j=0}^{k-1}\binom Kj X_0(z)^{K-j}Y_0(z)^j,
                       \qquad 1\le k\le K .
\end{equation}
For $z=e^{\iu\theta}$ the two letters are $\cos^2\theta$ and $\sin^2\theta$. Thus on the unit circle $\chi$ is the probability of fewer than $k$ successes in $K$ trials with success probability $\sin^2\theta$, a classical binomial sum \cite[Eq.~8.17.5]{DLMF}. At the points $\pm\iu$ where $|P|$ is largest, $\chi$ vanishes to order $2(K-k+1)$. At $\pm1$, where the correlations $-z$ obstruct continuation of the Gaussian integral, $1-\chi$ vanishes to order $2k$.
More precisely, in the sum for $\chi$ the smallest power of $X_0$ is $K-k+1$ and occurs only at $j=k-1$. There $Y_0(\pm\iu)=1$. In the complementary binomial sum the smallest power of $Y_0$ is $k$ and occurs only at $j=k$, where $X_0(\pm1)=1$. Each of the two letters has a double zero at the indicated pair of points. Hence in neither case can the leading term disappear by cancellation.

The idea of separating the two parts of the circle occurs in Ren \cite[Eqs.~(15)--(18)]{Ren}, who splits the correlation by means of complementary cutoffs. In terms of the regularised incomplete beta integral
\[
 I_t(k,s)=\frac{\int_0^t u^{k-1}(1-u)^{s-1}\dd u}{\int_0^1 u^{k-1}(1-u)^{s-1}\dd u},
\]
Ren uses $1-I_t(7,7)$ on a transition interval, with $t$ a rescaled angular variable. Uyar \cite[Section~3]{Uyar} uses $1-I_t(12,12)$ to split the fourth angular derivative. Both functions are extended by constants on either side of the interval. In \eqref{cut} we have $\chi(e^{\iu\theta})=1-I_{\sin^2\theta}(k,K-k+1)$ on the whole circle. In this way we obtain a Laurent polynomial and may prescribe the two orders of vanishing independently by taking $K=k+s-1$.

\subsection*{The effect of the two orders of vanishing}
As in Section~\ref{local}, $F$ may be any measurable function on $\R^{1+d}$ with values in $[-1,1]$. We write $\mathrm{He}_j=\sqrt{j!}\,h_j$ for the probabilists' Hermite polynomials and denote by $Z$ a standard Gaussian random variable.

\begin{proposition}\label{filtered}
Let $d\ge1$ and $1\le k\le K$. Let $P(z)=pz-qz^3$ with $p,q>0$, $p+q=1$, and put $s=K-k+1$. There is a constant $C$, depending only on $p,d,K,k$, such that for all integers $a,N\ge0$,
\begin{equation}\label{twoparts}
 \norm{\chi P^a}_{\rm A}\le\frac{C}{(1+a)^s},\qquad
 \tail_N((1-\chi)\HH_{F,P})\le\frac{C}{(1+N)^k}.
\end{equation}
More precisely, we have
\begin{equation}\label{eq:leading}
 \lim_{a\to\infty}a^s\norm{\chi P^a}_{\rm A}
   =\frac{\binom K{k-1}}{(4pq)^s}\,\E|\mathrm{He}_{2s}(Z)|
\end{equation}
and
\begin{equation}\label{eq:weighted}
 \sup_{|F|\le1}\sum_{m\in\mathbb Z}(1+|m|)^k\big|\coef m\big((1-\chi)\HH_{F,P}\big)\big|\le C .
\end{equation}
For each fixed $F$ we have $\tail_N((1-\chi)\HH_{F,P})=o(N^{-k})$. The uniform exponent $k$ is optimal even for odd signs of one auxiliary variable. Indeed,
\begin{equation}\label{eq:oddsharp}
 \liminf_{N\to\infty} N^k\sup_f \tail_N((1-\chi)\HH_{F,P})
 \ge\binom Kk\,\E|\mathrm{He}_{2k}(Z)|\,\frac8{\pi^2}
       \sum_{\substack{j\ge1\\j\ {\rm odd}}}\frac1{j^{2k+2}},
\end{equation}
where $F(u,x)=f(x_1)$ and the supremum is taken over all odd $f$ with $|f|=1$ almost everywhere. For $f=f_N$ given by $f_N(x)=\sgn\sin(\sqrt{N+N^{3/4}}\,x)$ the normalised tail converges to the right-hand side.
\end{proposition}

Since $\chi P^a(-z)^b$ has no exponent greater than $3a+b+2K$, it follows from \eqref{hermite} and \eqref{twoparts} that
\[
 \tail_N(\HH_{F,P})\le C\sum_{3a+b+2K>N}\frac{C_F(a,b)}{(1+a)^s}
                  +\frac{C}{(1+N)^k}.
\]
Increasing $k$ at fixed $K$ improves the second power of decay at the expense of the first.

\subsection*{An equivalent estimate for the Hermite energies}
To prove \eqref{eq:weighted} one might first try to dispense with the distinguished coordinate by taking $F(u,x)=f(x)$. We shall see that this entails no loss of generality. For real $f,g\in L^2(\gamma_d)$ let $\Pi_m$ be the orthogonal projection onto the span of the $h_\alpha$ with $|\alpha|=m$, and put
\[
 e_m(f,g)=(\Pi_m f\mid\Pi_m g)_{L^2(\gamma_d)},\qquad e_m(f)=e_m(f,f).
\]
We extend these sequences by zero to the negative integers and write $(\Delta_2 e)_m=e_m-e_{m-2}$. The step size two comes from multiplication of the generating function by $1-z^2$, which vanishes at both $1$ and $-1$.

\begin{proposition}\label{prop:energies}
Let $d,k\ge1$. For any $K\ge k$ and any $P$ satisfying the assumptions of Theorem~\ref{localthm}, the uniform estimate \eqref{eq:weighted}, with a constant allowed to depend on $P,d,K,k$, is equivalent to
\begin{equation}\label{eq:energy}
 B_{d,k}:=\sup_{|f|\le1}\sum_{m\ge0}(1+m)^k\big|(\Delta_2^{2k}e(f))_m\big|<\infty .
\end{equation}
The supremum is taken over the measurable functions $f\colon\R^d\to[-1,1]$.
\end{proposition}

\begin{proof}
For a Laurent series $g$ put $\norm{g}_{{\rm A},k}=\sum_m(1+|m|)^k|\coef m g|$. This norm is submultiplicative since $1+|m+n|\le(1+|m|)(1+|n|)$. With $D(z)=1-z^2$ we have
\[
 1-\chi=D^{2k}L,\qquad
 L(z)=\frac{(-1)^k}{4^k z^{2k}}\sum_{j=k}^K\binom Kj X_0(z)^{K-j}Y_0(z)^{j-k}.
\]
On the unit circle all the terms of the binomial sum are nonnegative. The term $j=k$ is positive when $X_0>0$, and the term $j=K$ equals one when $X_0=0$. Hence $1/L$ is holomorphic on an annulus about the unit circle. Its Laurent coefficients decay exponentially in both directions. Thus $L$ and $1/L$ have finite $\norm{\cdot}_{{\rm A},k}$-norm, and we may replace $1-\chi$ in \eqref{eq:weighted} by $D^{2k}$.
Indeed, choose circles of radii $r<1<R$ in this annulus, with the entire closed annulus between them contained in the domain of $1/L$. If $M$ bounds $|1/L|$ there, Cauchy's formula bounds the coefficients at $m$ and $-m$ by $MR^{-m}$ and $Mr^m$, respectively, for $m\ge0$. Both estimates are summable after multiplication by $(1+m)^k$. Multiplication by $L$ and by its inverse thus gives the two norm inequalities required for the replacement.

For $F(u,x)=f(x)$ we have $\HH_{F,P}(z)=\sum_{m\ge0}e_m(f)(-z)^m$. Consequently
\[
 \coef m(D^{2k}\HH_{F,P})=(-1)^m(\Delta_2^{2k}e(f))_m.
\]
This proves the necessity of \eqref{eq:energy}.

Conversely, suppose that \eqref{eq:energy} holds. If $|f|,|g|\le1$, then $(f\pm g)/2$ take values in $[-1,1]$. The identity
\[
 e_m(f,g)=e_m\big((f+g)/2\big)-e_m\big((f-g)/2\big)
\]
therefore gives the bound $2B_{d,k}$ for the sum in \eqref{eq:energy} with $e(f,g)$ in place of $e(f)$. Let $R>1$ and $M_R$ be as in Theorem~\ref{localthm}. With $f_u=F(u,\cdot)$ the functions $H_b$ in its proof are given by
\[
 H_b(z)=\int_{\R^2} e_b(f_u,f_v)\dd\mu_{P(z)}(u,v),\qquad |z|\le R .
\]
We put $H_b=0$ for $b<0$ and take differences in the index $b$. Since $\mu_{P(z)}$ has total variation at most $M_R$ on $|z|=R$, we have
\[
 \sum_{b\ge0}(1+b)^k\big|(\Delta_2^{2k}H)_b(z)\big|
 \le 2M_R B_{d,k}\qquad (|z|=R).
\]
As in the proof of Theorem~\ref{localthm}, Cauchy's formula, with the sum taken inside the integral over the circle, gives
\[
 \sum_{b\ge0}(1+b)^k\big|\coef\ell(\Delta_2^{2k}H)_b\big|
 \le 2M_R B_{d,k}R^{-\ell}\qquad(\ell\ge0).
\]
For $|z|<1$ we have $D(z)^{2k}\HH_{F,P}(z)=\sum_{b\ge0}(-z)^b(\Delta_2^{2k}H)_b(z)$. To check the index, multiplying by $z^{2j}$ replaces $H_b$ by $H_{b-2j}$ and does not change $(-1)^b$. Thus the coefficient of degree $m$ is
\[
 \sum_{b+\ell=m}(-1)^b[z^\ell](\Delta_2^{2k}H)_b.
\]
Taking absolute values, summing first in $b$ at fixed $\ell$, and using $(1+b+\ell)^k\le(1+b)^k(1+\ell)^k$, we obtain
\[
 \norm{D^{2k}\HH_{F,P}}_{{\rm A},k}
 \le 2M_R B_{d,k}\sum_{\ell\ge0}(1+\ell)^kR^{-\ell}.
\]
Multiplication by $L$ gives \eqref{eq:weighted}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:leading} and \eqref{eq:weighted} in Proposition~\ref{filtered}]
\emph{The first estimate and its leading constant.}
Putting $w=-z^2$ we have
\[
 P(z)^a=z^a(p+qw)^a,\qquad
 X_0(z)=-\frac{(1-w)^2}{4w},\qquad Y_0(z)=\frac{(1+w)^2}{4w}.
\]
It follows from \eqref{cut} that $\chi(z)=(1-w)^{2s}Q(w)$ for a Laurent polynomial $Q$. After division by $(1-w)^{2s}$ only the term $j=k-1$ contributes at $w=1$, so that
\[
 Q(1)=\frac{(-1)^s}{4^s}\binom K{k-1}.
\]
The substitution $w=-z^2$ and multiplication by $z^a$ preserve the sum of the moduli of the coefficients. To exploit the zero at $w=1$ we therefore need the asymptotic behaviour of the differences of the binomial probabilities
\[
 b_a(m)=\binom am q^mp^{a-m}\quad(0\le m\le a),\qquad
 (\nabla b_a)(m)=b_a(m-1)-b_a(m),
\]
where $b_a$ is extended by zero. Indeed, the generating polynomial of $\nabla^r b_a$ is $(w-1)^r(p+qw)^a$.

The upper bound for these differences may be found in Roos \cite[Lemma~4]{Roos}. To obtain the leading constant as well, we give the short argument based on the Krawtchouk identities in the proof of that lemma. For fixed $r\ge1$ put $n=a+r$, let $X_n$ have the binomial distribution with parameters $n,q$, and define $K_j(m)$ by
\[
 G_m(t)=(1-qt)^{n-m}(1+pt)^m=\sum_{j=0}^n K_j(m)t^j,\qquad 0\le m\le n .
\]
By the binomial theorem,
\[
 \E w^{X_n}G_{X_n}(t)=\big(p+qw+pq(w-1)t\big)^n,\qquad
 \E G_{X_n}(t)G_{X_n}(u)=(1+pqtu)^n.
\]
For instance, in one Bernoulli trial the two possible factors of $G_{X_n}(t)$ are $1-qt$ and $1+pt$, with probabilities $p$ and $q$. Thus in the first expectation the single-trial mean is $p(1-qt)+qw(1+pt)$. In the second it is $p(1-qt)(1-qu)+q(1+pt)(1+pu)=1+pqtu$. Independence gives the $n$th powers.
Comparing the coefficients of $w^mt^r$ in the first identity and of $t^ru^r$ in the second gives, with $A_{n,r}=\binom nr(pq)^r$,
\[
 b_n(m)K_r(m)=A_{n,r}(\nabla^r b_a)(m),\qquad
 \E |K_r(X_n)|^2=A_{n,r}.
\]
Consequently
\begin{equation}\label{eq:kraw}
 \norm{\nabla^r b_a}_{\ell^1}=\frac{\E|K_r(X_n)|}{A_{n,r}}\le A_{n,r}^{-1/2}.
\end{equation}

We recall how the Hermite polynomials arise in the limit. See also \cite{Min} for a higher order expansion. For $x=(m-nq)/\sqrt{npq}$ in a bounded interval and $t=v/\sqrt{npq}$, Taylor expansion gives
\[
 \log G_m(t)=(m-nq)t-\tfrac12\big((n-m)q^2+mp^2\big)t^2+O(n|t|^3)
             =xv-\tfrac12v^2+O(n^{-1/2}).
\]
Here the logarithm is taken to be zero at the origin and the error is uniform for $v$ in each fixed complex disc. Comparing coefficients by Cauchy's formula and using $e^{xv-v^2/2}=\sum_{j\ge0}\mathrm{He}_j(x)v^j/j!$, we obtain
\[
 \frac{K_r(m)}{(npq)^{r/2}}=\frac{\mathrm{He}_r(x)}{r!}+o(1)
\]
uniformly for bounded $x$. By the central limit theorem the standardised variables $(X_n-nq)/\sqrt{npq}$ are tight and converge in distribution to $Z$. Thus $K_r(X_n)/(npq)^{r/2}$ converges in distribution to $\mathrm{He}_r(Z)/r!$. Its second moment is $\binom nr/n^r\le1/r!$, so we may pass to the limit in the first absolute moments. Since $A_{n,r}\sim(npq)^r/r!$ and $n=a+r$, \eqref{eq:kraw} gives
\[
 \lim_{a\to\infty}(apq)^{r/2}\norm{\nabla^r b_a}_{\ell^1}=\E|\mathrm{He}_r(Z)|.
\]
Explicitly, the second moment bound gives
$\E[|Y_n|1_{\{|Y_n|>A\}}]\le1/(r!A)$ for $Y_n=K_r(X_n)/(npq)^{r/2}$. We may consequently truncate the absolute value at $A$, apply convergence in distribution and then let $A\to\infty$. The factor $r!$ in the limiting first moment cancels the one in $A_{n,r}$.

Finally, $Q(w)=Q(1)+(w-1)Q_1(w)$ for a Laurent polynomial $Q_1$. By the reverse triangle inequality and \eqref{eq:kraw} with $r=2s+1$,
\[
 \Big|\norm{\chi P^a}_{\rm A}-|Q(1)|\,\norm{\nabla^{2s}b_a}_{\ell^1}\Big|
 \le \norm{Q_1}_{\rm A}\norm{\nabla^{2s+1}b_a}_{\ell^1}=O(a^{-s-1/2}).
\]
Taking $r=2s$ in the limit formula now proves \eqref{eq:leading}. Its right hand side is strictly positive, which also proves the optimality of $s$.

\emph{The second estimate.}
On the closed unit disc $|P(z)|=1$ only at $z=\pm\iu$, and $P(\pm\iu)=\pm\iu$. Thus $|\Re P(z)|<1$ on a disc of radius $R>1$. By Proposition~\ref{prop:energies} it suffices to prove \eqref{eq:energy}.

For real $g,h\in L^2(\gamma_d)$ put $J_{g,h}(z)=\sum_{m\ge0}e_m(g,h)z^m$. As in \cite[Lemma~2.5]{HJM}, the Cauchy--Schwarz inequality and Parseval's identity give
\[
 \norm{J_{g,h}}_{\rm A}\le\sum_{m\ge0}\norm{\Pi_m g}_2\norm{\Pi_m h}_2
 \le\norm g_2\norm h_2 .
\]
For $-1<t<1$ the Hermite identity of Section~\ref{scheme} gives
\[
 J_{g,h}(t)=\int_{\R^d\times\R^d}g(x)h(y)\rho_t(x,y)\dd x\dd y,\qquad
 \rho_t(x,y)=\frac{\exp\!\big(-\frac{|x|^2+|y|^2-2t(x\mid y)}{2D(t)}\big)}
 {(2\pi)^d D(t)^{d/2}},
\]
where $D(t)=1-t^2$. The coefficients to be estimated in \eqref{eq:energy} are those of $D^{2k}J_{f,f}$. To obtain the weight $(1+m)^k$ it suffices to bound the coefficient norm of the $k$th derivative of this product.

Differentiation of Gaussian densities is also used in \cite[Appendix~C.4]{HJM} and \cite[Section~5]{Peng}. Here we can compensate for each differentiation by two powers of $D$. Indeed,
\[
 B(t,x,y):=D(t)^2\partial_t\log\rho_t(x,y)
   =d\,tD(t)+(1+t^2)(x\mid y)-t(|x|^2+|y|^2).
\]
Starting with $R_0=1$ and putting $R_{j+1}=D^2\partial_tR_j+\big(B-4(k-j)tD\big)R_j$ for $0\le j<k$, we obtain by induction
\[
 \partial_t^j(D^{2k}\rho_t)=D^{2(k-j)}R_j\rho_t,\qquad 0\le j\le k.
\]
In fact, differentiating the right-hand side gives three terms, according as the derivative falls on $D^{2(k-j)}$, on $R_j$ or on $\rho_t$. After division by $D^{2(k-j-1)}\rho_t$ they are $-4(k-j)tDR_j$, $D^2\partial_tR_j$ and $BR_j$, respectively. This is the reason for taking precisely $2k$ differences in \eqref{eq:energy}.
In particular $R_k$ is a polynomial in all its variables. We write it as the finite sum $\sum_{\alpha,\beta}r_{\alpha\beta}(t)x^\alpha y^\beta$.

On compact subintervals of $(-1,1)$ the differentiated densities are dominated by a polynomial times an integrable Gaussian, since the covariance eigenvalues $1\pm t$ are bounded above and bounded away from zero. Thus we may differentiate under the integral. With $f_\alpha(x)=x^\alpha f(x)$ we obtain
\[
 (D^{2k}J_{f,f})^{(k)}=\sum_{\alpha,\beta}r_{\alpha\beta}J_{f_\alpha,f_\beta}.
\]
The identity holds first on $(-1,1)$ and hence throughout the open unit disc by holomorphy. The advantage of allowing two different functions in $J_{g,h}$ is now apparent. For $|f|\le1$ we have
\[
 \norm{(D^{2k}J_{f,f})^{(k)}}_{\rm A}
 \le\sum_{\alpha,\beta}\norm{r_{\alpha\beta}}_{\rm A}
       \norm{x^\alpha}_{L^2(\gamma_d)}\norm{x^\beta}_{L^2(\gamma_d)} .
\]
This bound depends only on $d$ and $k$. The left hand side equals
\[
 \sum_{m\ge k}m(m-1)\cdots(m-k+1)\big|(\Delta_2^{2k}e(f))_m\big|.
\]
For $m\ge2k$ every factor is at least $(1+m)/2$. The remaining terms of \eqref{eq:energy} are bounded by $(2k)^k\norm{D^{2k}J_{f,f}}_{\rm A}\le (2k)^k4^k$. This proves \eqref{eq:energy} and hence \eqref{eq:weighted}. For fixed $F$ the sum of the terms in \eqref{eq:weighted} with $m>N$ tends to zero and dominates $(1+N)^k\tail_N((1-\chi)\HH_{F,P})$. This proves both the uniform bound and the assertion for fixed $F$.

This proves \eqref{twoparts}. We defer the lower bound \eqref{eq:oddsharp} until we have computed the asymptotic tail for periodic functions.
\end{proof}

\subsection*{Extremising periodic profiles}
Let $\mathcal P$ be the set of real $2\pi$-periodic measurable functions $g$ with $|g|\le1$. For $t>0$ put $F_{t,g}(u,x)=g(\sqrt t\,x_1)$. Write $a_0$ for the mean of $g$ and, for $j\ge1$, put
\[
 a_j=\frac1\pi\int_0^{2\pi}g(x)\cos(jx)\dd x,\qquad
 b_j=\frac1\pi\int_0^{2\pi}g(x)\sin(jx)\dd x .
\]
Thus $a_j,b_j$ depend on $g$. We write
\[
 d_j(g)^2=a_j^2+b_j^2,\qquad
 S_s(g)=\sum_{j\ge1}\frac{d_j(g)^2}{j^{2s}},\qquad
 g_*(x)=\sgn\sin x ,
\]
where $d_j(g)\ge0$ and $s\ge1$ is real. By Parseval's identity $\sum_{j\ge1}d_j(g)^2\le2$. To measure the distance to the translates of $g_*$ we use
\[
 \delta(g)=\min_{\theta\in[0,2\pi]}\frac1{2\pi}\int_0^{2\pi}|g(x)-g_*(x-\theta)|\dd x .
\]
Put $M_k=\E|\mathrm{He}_{2k}(Z)|$ and $M_k(v)=\E[|\mathrm{He}_{2k}(Z)|\mathbf1_{\{Z\le v\}}]$. For the remainder of this section we abbreviate $T_N(F)=\tail_N((1-\chi)\HH_{F,P})$. As $F_{t,g}$ does not depend on the first coordinate, the polynomial $P$ plays no role.

\begin{proposition}\label{periodicmax}
Let $1\le k\le K$. As $N\to\infty$, uniformly for $g\in\mathcal P$ and $t\ge N$, we have
\begin{equation}\label{periodicformula}
 N^kT_N(F_{t,g})=\tfrac12\binom Kk\left(\frac Nt\right)^k
 \left(M_k S_k(g)-d_1(g)^2 M_k\left(\frac{N-t}{\sqrt t}\right)\right)+o(1).
\end{equation}
In particular
\begin{equation}\label{periodiclimit}
 \lim_{N\to\infty} N^k\sup_{t\ge N,\ g\in\mathcal P} T_N(F_{t,g})
 =\tfrac12\binom Kk M_k S_k(g_*)
 =\binom Kk M_k\,\frac8{\pi^2}\sum_{\substack{j\ge1\\j\ {\rm odd}}}j^{-2k-2}.
\end{equation}
For $t_N\ge N$ and $g_N\in\mathcal P$ the sequence $N^kT_N(F_{t_N,g_N})$ tends to this value if and only if
\begin{equation}\label{periodiccond}
 \frac{t_N}N\to1,\qquad\frac{t_N-N}{\sqrt N}\to\infty,\qquad
 \delta(g_N)\to0 .
\end{equation}
The same supremum limit holds if $g$ is required to be an odd sign almost everywhere. Moreover, for every real $s\ge1$ and every $g\in\mathcal P$ we have
\begin{equation}\label{periodicdeficit}
 S_s(g_*)-S_s(g)\ge(1-4^{-s})S_s(g_*)\,\delta(g)^2.
\end{equation}
The constant is best possible, even for odd signs. Equality holds precisely for the translates of $g_*(x)$ and $g_*(2x)$, up to changes on a null set.
\end{proposition}

\begin{proof}
We divide the proof into two parts. We first compute the contribution of each Fourier harmonic. A harmonic of frequency $j$ contributes almost entirely in a neighbourhood of degree $j^2t$. Only for $j=1$ can the boundary of the tail pass through this neighbourhood. This accounts for the subtraction in \eqref{periodicformula}. We then maximise the resulting Fourier sum and estimate the deficit from its maximum.
\emph{Differences of Poisson probabilities.}
For $\mu>0$ put $\pi_\mu(m)=e^{-\mu}\mu^m/m!$ for $m\ge0$ and zero otherwise. We first need the following analogue of \eqref{eq:kraw}. For either parity $i=0,1$ and fixed $r\ge1$ we have
\begin{equation}\label{poissondifference}
 \lim_{\mu\to\infty}\mu^{r/2}\sum_{m\equiv i\ (2)}|\nabla^r\pi_\mu(m)|
       =\tfrac12\E|\mathrm{He}_r(Z)|,\qquad
 \norm{\nabla^r\pi_\mu}_{\ell^1}\le\sqrt{r!}\,\mu^{-r/2}.
\end{equation}
Indeed, for $X$ of law $\pi_\mu$ define $A_r(m)$ by $G_m(t)=e^{-\mu t}(1+t)^m=\sum_{r\ge0} A_r(m)t^r$. The identities
\[
 \E w^XG_X(t)=e^{\mu(w-1)}e^{\mu(w-1)t},\qquad \E G_X(t)G_X(v)=e^{\mu tv}
\]
give $\E A_r(X)^2=\mu^r/r!$ by comparison of the coefficients of $t^rv^r$ in the second identity. In the first identity we have
\[
 [t^r]\E w^XG_X(t)=\frac{\mu^r}{r!}(w-1)^re^{\mu(w-1)} .
\]
Comparing coefficients of $w^m$ gives $\pi_\mu(m)A_r(m)=(\mu^r/r!)\nabla^r\pi_\mu(m)$. In particular,
\[
 \mu^{r/2}\sum_{m\in D}|\nabla^r\pi_\mu(m)|
 =r!\,\E\big[|\mu^{-r/2}A_r(X)|\mathbf1_{\{X\in D\}}\big]
 \quad(D\subseteq\mathbb Z).
\]
Cauchy--Schwarz bounds the right-hand side by $\sqrt{r!\,\mathbb P(X\in D)}$. For the limiting assertion put $x=(m-\mu)/\sqrt\mu$. We have
\[
 -\sqrt\mu\,v+m\log(1+v/\sqrt\mu)
 =xv-\tfrac12v^2+O(\mu^{-1/2})
\]
uniformly on bounded sets of $x$ and $v$. Exponentiating and applying Cauchy's formula on a fixed circle about zero, as for the binomial probabilities, we conclude that $\mu^{-r/2}A_r(m)-\mathrm{He}_r(x)/r!\to0$ uniformly for bounded $x$.

Each parity has asymptotic mass $1/2$ and the same conditional normal limit for $(X-\mu)/\sqrt\mu$. To see this, the ordinary characteristic function tends to $e^{-t^2/2}$, whereas
\[
 \big|\E(-1)^X e^{\iu t(X-\mu)/\sqrt\mu}\big|
   =e^{-\mu(1+\cos(t/\sqrt\mu))}\longrightarrow0 .
\]
Indeed $\mathbf1_{\{X\equiv i\ (2)\}}=(1+(-1)^i(-1)^X)/2$. The corresponding characteristic function with this indicator tends to $\tfrac12e^{-t^2/2}$. Taking $t=0$ gives the limiting mass, and division by that mass gives the conditional limit. The second moments of $\mu^{-r/2}A_r(X)$ under the conditional laws are bounded by $1/(r!\,\mathbb P(X\equiv i\ (2)))$, uniformly for large $\mu$. Thus the conditional first absolute moments converge to $\E|\mathrm{He}_r(Z)|/r!$. Multiplication by $r!$ and the parity probability proves \eqref{poissondifference}.

Let $E_\mu(z)=\sum_{m\ge0}\pi_\mu(m)z^m$ and for $i=0,1$ let $E_\mu^{(i)}$ consist of its terms with $m\equiv i\pmod2$. With $L$ from the proof of Proposition~\ref{prop:energies} we may write
\[
 1-\chi(z)=(1-z)^{2k}Q(z),\qquad Q(z)=(1+z)^{2k}L(z),\qquad Q(1)=(-1)^k\binom Kk .
\]
Multiplication by $1-\chi$ preserves parity. Hence $(1-\chi)E_\mu^{(i)}$ is the part of $(1-\chi)E_\mu$ of parity $i$. Subtracting $Q(1)(1-z)^{2k}E_\mu$ from the full series $(1-\chi)E_\mu$ leaves a series of coefficient norm $O(\mu^{-k-1/2})$, by factoring $Q(z)-Q(1)$ and using \eqref{poissondifference}. We conclude that
\begin{equation}\label{poissonlimit}
 \lim_{\mu\to\infty}\mu^k\norm{(1-\chi)E_\mu^{(i)}}_{\rm A}
   =\tfrac12\binom Kk\E|\mathrm{He}_{2k}(Z)| .
\end{equation}
We also have $\norm{(1-\chi)E_\mu^{(i)}}_{\rm A}\le C\mu^{-k}$ for all $\mu>0$. Indeed this follows from $\norm Q_{\rm A}\norm{\nabla^{2k}\pi_\mu}_{\ell^1}\le\norm Q_{\rm A}\sqrt{(2k)!}\,\mu^{-k}$. Moreover, after multiplication by $\mu^k$, the coefficient norm outside $|m-\mu|\le\mu^{2/3}$ tends to zero. Indeed, for the leading term this follows by Cauchy--Schwarz from the second moment of $A_{2k}(X)$ and $\mathbb P(|X-\mu|>\mu^{2/3})\le\mu^{-1/3}$, and the remainder is already negligible in the full norm.

We shall also need the corresponding assertion with an upper limit of summation. Uniformly for $v\in\R$ we have
\begin{equation}\label{movingcut}
 \mu^k\sum_{m\le\mu+v\sqrt\mu}\big|\coef m\big((1-\chi)E_\mu^{(i)}\big)\big|
 =\tfrac12\binom Kk M_k(v)+o(1).
\end{equation}
For fixed $v$ insert the indicator of $(X-\mu)/\sqrt\mu\le v$ in the proof of \eqref{poissondifference}. The normal law has no atom at $v$ and the same second moment bound applies. Replacing $Q(z)$ by $Q(1)$ introduces an error tending to zero even in the full scaled coefficient norm.

To check uniformity, denote the left hand side by $F_\mu(v)$ and its limit by $F(v)$. Extend both functions to $\pm\infty$ by their limits. Convergence holds at $-\infty$ since the values there are zero, and at $+\infty$ by \eqref{poissonlimit}. Given $\epsilon>0$, choose $-\infty=v_0<\cdots<v_l=+\infty$ so that $F(v_{i+1})-F(v_i)\le\epsilon$ for all $i$. This is possible by continuity. For $v_i\le v\le v_{i+1}$, monotonicity of both functions gives
\[
 |F_\mu(v)-F(v)|\le \epsilon+\max_{0\le j\le l}|F_\mu(v_j)-F(v_j)|.
\]
The maximum tends to zero, as required.

\emph{The harmonics.}
For $m\ge1$ put $c_{jm}=a_j$ if $m$ is even and $c_{jm}=b_j$ if $m$ is odd. Fourier expansion gives
\[
 \E g(\sqrt t\,Z)h_m(Z)=(-1)^{\lfloor m/2\rfloor}
 \sum_{j\ge1} c_{jm} e^{-j^2t/2}\frac{(j\sqrt t)^m}{\sqrt{m!}} .
\]
Indeed the Fej\'er means are bounded by one and converge almost everywhere, so we may integrate them against $h_m$ by dominated convergence. Now use $\E e^{\iu vZ}h_m(Z)=(\iu v)^m e^{-v^2/2}/\sqrt{m!}$. The resulting series is absolutely convergent by Cauchy--Schwarz. For $m=0$ we have $\E g(\sqrt t\,Z)=a_0+\sum_{j\ge1}a_j e^{-j^2t/2}$. Put $c=a_0^2+2a_0\sum_{j\ge1}a_j e^{-j^2t/2}$. Squaring and using the reversed correlation gives
\[
 \HH_{F_{t,g},P}(z)=c+\sum_{j,l\ge1} e^{-(j-l)^2t/2}
 \big(a_ja_l E_{jlt}^{(0)}(z)-b_jb_l E_{jlt}^{(1)}(z)\big).
\]
To verify the formula, the product of the two factors belonging to frequencies $j,l$ at degree $m$ is, apart from $c_{jm}c_{lm}$,
\[
 e^{-(j^2+l^2)t/2}\frac{(jlt)^m}{m!}
 =e^{-(j-l)^2t/2}\pi_{jlt}(m).
\]
The two signs $(-1)^{\lfloor m/2\rfloor}$ disappear on squaring, whereas the power $(-z)^m$ introduces a minus sign on the odd terms. For $m=0$ the terms not involving $a_0$ are included in $E_{jlt}^{(0)}$. The remaining ones are exactly $c$.
The term $c$ does not contribute above $N$ once $N\ge2K$. For a fixed integer $h$ the sum of $|a_ja_l|+|b_jb_l|$ over $j-l=h$ is bounded by $\sum_j d_j(g)^2\le2$, by Cauchy--Schwarz. Also $\norm{E_\mu^{(i)}}_{\rm A}\le1$. Thus the double series converges absolutely in coefficient norm. After multiplication by $1-\chi$ the terms with $j\ne l$ cost at most
\[
 4\norm{1-\chi}_{\rm A}\sum_{h\ge1}e^{-h^2t/2}
 \le4\norm{1-\chi}_{\rm A}\frac{e^{-t/2}}{1-e^{-t/2}} .
\]
This is $o(t^{-k})$ uniformly in the choice of $g$.

For the diagonal terms first retain $1\le j\le J$, with $J$ fixed. Put $\mu_j=j^2t$ and $I_j=\{m:|m-\mu_j|\le\mu_j^{2/3}\}$. Consecutive centres differ by $(2j+1)t$, whereas the sum of the radii is $O_J(t^{2/3})$. Thus these intervals are disjoint for all sufficiently large $N$ and $t\ge N$. For $j\ge2$ they lie wholly above $N$ since $\mu_j\ge4t$.

By the localisation following \eqref{poissonlimit}, restricting the $j$th summand to $I_j$ costs $o(t^{-k})$, uniformly for $g\in\mathcal P$ and $t\ge N$, as $N\to\infty$. The sum of the absolute values is additive for the restricted summands. Within a summand the even and odd coefficients also have disjoint supports. Hence for $2\le j\le J$ its contribution to $t^k T_N$ is
\[
 \frac12\binom Kk M_k\,\frac{a_j^2+b_j^2}{j^{2k}}+o(1).
\]
For $j=1$ use \eqref{movingcut} to subtract the mass on $m\le N$. This gives
\[
 \frac12\binom Kk d_1(g)^2\Big(M_k-M_k\big((N-t)/\sqrt t\big)\Big)+o(1).
\]
The discarded diagonal terms, after multiplication by $t^k$, cost at most
$C\sum_{j>J}d_j(g)^2j^{-2k}\le2C J^{-2k}$. The same estimate, with a possibly different constant, bounds the tail of the proposed limit. Given an error tolerance, first take $J$ large enough for these two estimates and then take $N$ large for the finite sum. Multiplication by $(N/t)^k\le1$ proves \eqref{periodicformula} with the stated uniformity.

\emph{Maximising the limiting expression.}
We now consider the Fourier sum $S_s$ for arbitrary real $s\ge1$. We reserve a part of the first harmonic to control the distance to a maximiser. Put $\lambda_s=1/2$ for $1\le s<3/2$ and $\lambda_s=3/5$ for $s\ge3/2$. For $r=2s,2s+2$ define
\[
 L_r(x)=\sum_{j\ge1}\frac{\cos(jx)}{j^r}-\lambda_s\cos x .
\]
We claim that $L_r(x)$ is a strictly increasing function of $\cos x$. Indeed, using the power series for the logarithm we obtain
\[
 L_r(x)+\lambda_s\cos x=-\frac1{2\Gamma(r-1)}
 \int_0^\infty v^{r-2}\log(1-2e^{-v}\cos x+e^{-2v})\dd v .
\]
For $v>0$ the logarithm with the factor $-1/2$ is the real part of $\sum_{j\ge1}e^{-jv}e^{\iu jx}/j$. The substitution $y=jv$ gives $\int_0^\infty v^{r-2}e^{-jv}\dd v=\Gamma(r-1)j^{1-r}$, which accounts for the power $j^{-r}$.
Termwise integration is justified by $\sum_{j\ge1}j^{-r}<\infty$. As a function of $u=\cos x$, the integrand including the factor $-1/2$ but omitting $v^{r-2}$ has derivative $e^{-v}/(1-2e^{-v}u+e^{-2v})$. Its minimum occurs at $u=-1$. Integrating the strict inequality for secant slopes shows that every secant slope of the right hand side exceeds
\[
 \E\big[(1+e^{-V})^{-2}\big],\qquad \mathbb P(V\in\dd v)=\frac{v^{r-2}e^{-v}}{\Gamma(r-1)}\dd v,\quad v>0 .
\]
For $r=2$ this expectation is $\int_0^1(1+y)^{-2}\dd y=1/2$, by the substitution $y=e^{-v}$. We claim that it is at least $1/2$ for all $r\ge2$ and at least $16/25$ for $r\ge3$.
To verify the two comparisons, for an exponential random variable $V_0$ of mean one put $a(v)=(1+e^{-v})^{-2}$ and $b(v)=v^{r-2}$. If $V_0'$ is an independent copy, then
\[
 2\big(\E[a(V_0)b(V_0)]-\E[a(V_0)]\E[b(V_0)]\big)
 =\E\big[(a(V_0)-a(V_0'))(b(V_0)-b(V_0'))\big]\ge0.
\]
Dividing by $\E b(V_0)$ gives the first comparison. For the second, $\E e^{-V}=2^{1-r}$ by the gamma integral. Jensen's inequality for the convex function $y\mapsto(1+y)^{-2}$ gives the lower bound $(1+2^{1-r})^{-2}\ge16/25$ for $r\ge3$. In particular the secant slopes remain strictly positive after subtracting $\lambda_s u$.

Consider
\[
 \Phi(g)=S_s(g)-\lambda_s d_1(g)^2
 =\frac1{\pi^2}\int_0^{2\pi}\int_0^{2\pi} L_{2s}(x-y)g(x)g(y)\dd x\dd y .
\]
The set $\mathcal P$, regarded as a closed, bounded and convex subset of $L^2(0,2\pi)$, is weakly compact. The functional $\Phi$ is weakly continuous on this set, since its Fourier sums converge uniformly there by the bound on $\sum_j d_j(g)^2$. Among its maximisers take one for which $\int_0^{2\pi}g(x)\sin x\dd x$ is largest. It is a sign almost everywhere. Otherwise, on a set $E$ of positive measure less than $2\pi$ we would have $|g|\le1-\epsilon$ for some $\epsilon>0$. The average of the values of $\Phi$ at $g\pm\epsilon\mathbf1_E$ exceeds $\Phi(g)$ by $\epsilon^2\Phi(\mathbf1_E)>0$, since $\mathbf1_E$ is nonconstant and every nonconstant Fourier mode has positive weight.

To determine this sign, fix $0<\alpha<\pi$ and let $H_\alpha$ be the semicircle $\cos(x-\alpha)>0$. Reflect in its bounding diameter by $\sigma x=2\alpha+\pi-x$ modulo $2\pi$. For each $x\in H_\alpha$ put the larger of $g(x),g(\sigma x)$ at $x$ and the smaller at $\sigma x$. This operation cannot decrease $\Phi$. Indeed, for $x,y\in H_\alpha$,
\[
 \cos(x-y)-\cos(x-\sigma y)=2\cos(x-\alpha)\cos(y-\alpha)>0.
\]
Writing $A=L_{2s}(x-y)$ and $B=L_{2s}(x-\sigma y)$ we therefore have $A>B$. The sum of the four integrands obtained by reflection, apart from the factor $\pi^{-2}$, equals
\[
 \tfrac12(A+B)(g(x)+g(\sigma x))(g(y)+g(\sigma y))
 +\tfrac12(A-B)(g(x)-g(\sigma x))(g(y)-g(\sigma y)).
\]
Ordering the values replaces the last two differences by their moduli. Moreover $\sin x-\sin(\sigma x)=2\sin\alpha\cos(x-\alpha)>0$ on $H_\alpha$. Thus if the operation changed $g$ on a set of positive measure, the integral against $\sin x$ would strictly increase, contrary to our choice of $g$.

It follows that $g(x)\ge g(y)$ for almost every pair with $\sin x>\sin y$. Indeed, apply Fubini to $(x,\alpha)$ and use that for fixed $x$ the map $\alpha\mapsto 2\alpha+\pi-x$ covers the circle once as $\alpha$ ranges over $(0,\pi)$. Hence $\{g=1\}$ is an upper level set of $\sin x$ up to a null set. To see this, choose the upper level set of the same measure. If the two sets differed, taking $x$ and $y$ in the two opposite differences would contradict the ordering on a set of positive product measure.

We are left with a sign equal to one on an arc of length $2\theta$, $0\le\theta\le\pi$, and to minus one elsewhere. A translation leaves each $d_j$ unchanged. Centring the positive arc at zero, we obtain $b_j=0$ and $a_j=(2/\pi)\int_{-\theta}^\theta\cos(jx)\dd x=4\sin(j\theta)/(\pi j)$ for $j\ge1$.
Inserting these coefficients and using $2\sin^2(j\theta)=1-\cos(2j\theta)$ gives
\[
 \Phi(g)=\frac8{\pi^2}\big(L_{2s+2}(0)-L_{2s+2}(2\theta)\big).
\]
Our monotonicity assertion shows that the maximum occurs at $\theta=\pi/2$. Consequently $\Phi(g)\le\Phi(g_*)$ for every $g\in\mathcal P$. Since $d_1(g_*)=4/\pi$, this gives, with $A_s=S_s(g_*)$,
\begin{equation}\label{reserveprofile}
 A_s-S_s(g)\ge\lambda_s\big((4/\pi)^2-d_1(g)^2\big).
\end{equation}

\emph{The sharp distance estimate.}
Put $D_s=(1-4^{-s})A_s$. Write $\delta=\delta(g)$ and consider the function
\[
 f(y)=\frac1{2\pi}\int_0^{2\pi}g(x)g_*(x-y)\dd x
     =\frac1\pi\int_y^{y+\pi}g(x)\dd x-a_0.
\]
For $|a|\le1$ and $b=\pm1$ we have $|a-b|=1-ab$. Hence $\delta=1-\max f$ and $f(y+\pi)=-f(y)$ gives $\max f=\norm f_\infty$. In particular $0\le\delta\le1$. The two intervals of integration for $f(y+h)$ and $f(y)$ differ by a set of length at most $2|h|$ on the circle, giving the Lipschitz constant $2/\pi$. For odd $j$, the mean over $[y,y+\pi]$ of $\cos(jx)$ is $-2\sin(jy)/(\pi j)$, and that of $\sin(jx)$ is $2\cos(jy)/(\pi j)$. For positive even $j$ both means vanish. Thus $d_j(f)=2d_j(g)/(\pi j)$ for odd $j$ and zero otherwise. Parseval's identity now gives
\begin{equation}\label{oddprofile}
 \sum_{j\ {\rm odd}}\frac{d_j(g)^2}{j^2}
 =\frac{\pi^2}2\,\frac1{2\pi}\int_0^{2\pi}f(y)^2\dd y .
\end{equation}
For $g=g_*$ we have $f(y)=1-2y/\pi$ on $[0,\pi]$. This gives $A_1=\pi^2/6$.

Translate $f$ so that its first sine coefficient equals $d_1(f)$, and take its odd part. The resulting function vanishes at $0,\pi$ and has the same first sine coefficient. Its absolute value on $[0,\pi/2]$ is bounded by $\min(1-\delta,2y/\pi)$, with the reflected bound on $[\pi/2,\pi]$. Integrating against the sine and splitting at $\pi(1-\delta)/2$ gives
\[
 \frac2\pi d_1(g)=d_1(f)\le\frac4\pi\int_0^{\pi/2}\min(1-\delta,2y/\pi)\sin y\dd y
 =\frac8{\pi^2}\cos\frac{\pi\delta}2 .
\]
Indeed, for $a=\pi(1-\delta)/2$ the two integrals before multiplication by $4/\pi$ are $(2/\pi)(\sin a-a\cos a)$ and $(1-\delta)\cos a$. The cosine terms cancel. Thus $d_1(g)\le(4/\pi)\cos(\pi\delta/2)$.
For $0<\delta\le3/5$, concavity of the sine gives $\sin(\pi\delta/2)\ge(5/3)\sin(3\pi/10)\delta>(4/3)\delta$. By \eqref{reserveprofile} we obtain
\[
 A_s-S_s(g)>\frac{256\lambda_s}{9\pi^2}\delta^2>D_s\delta^2 .
\]
Indeed $A_s\le A_1=\pi^2/6$, so $D_s\le7\pi^2/48$ for $s\le3/2$ and $D_s\le\pi^2/6$ in general. For both comparisons one may use $\pi<3.142$.

For larger distances we estimate the odd and even harmonics separately. By \eqref{oddprofile} the odd harmonics contribute at most $\pi^2(1-\delta)^2/2$ to $S_s(g)$. The even harmonics contribute $4^{-s}S_s(h)$, where $h(y)=(g(y/2)+g(y/2+\pi))/2$. Indeed $h$ is $2\pi$-periodic and $d_j(h)=d_{2j}(g)$. By \eqref{reserveprofile} and $d_1(h)\le4/\pi$, this contribution is at most $4^{-s}A_s$. Thus
\[
 A_s-S_s(g)-D_s\delta^2
 \ge (1-\delta)\big(D_s(1+\delta)-\tfrac12\pi^2(1-\delta)\big).
\]
For the factorisation we used $A_s-4^{-s}A_s=D_s$ and $1-\delta^2=(1-\delta)(1+\delta)$.
We claim that $D_s\ge D_1=\pi^2/8$. In fact, since $d_j(g_*)=4/(\pi j)$ for odd $j$ and zero otherwise, termwise differentiation gives
\[
 \frac{\pi^2}{32}D_s'
 \ge 4^{-s}\log 2-\sum_{\substack{j\ge3\\j\ {\rm odd}}}\frac{\log j}{j^{2s+2}}
 \ge 4^{-s}\bigg(\log 2-4\sum_{j\ge3}j^{-3}\bigg)>0 .
\]
In the first inequality we kept the derivative of the first harmonic and discarded the positive contribution from differentiating $1-4^{-s}$ in all higher harmonics. In the second we used $\log j\le j$ and $(4/j^2)^s\le4/j^2$ for $j\ge3$, and $\sum_{j\ge3}j^{-3}\le1/27+1/18$. The differentiated series converges uniformly for $s\ge1$. It follows that the preceding lower bound for the deficit after subtraction of $D_s\delta^2$ is positive for $3/5<\delta<1$.
Indeed the expression in parentheses is bounded below by
$\pi^2(1+\delta)/8-\pi^2(1-\delta)/2=\pi^2(5\delta-3)/8$.

If $\delta=0$, the minimum defining $\delta$ is attained and $g$ is a translate of $g_*$. If $\delta=1$, then $f=0$ and all odd harmonics of $g$ vanish. Hence $g(x)=h(2x)$ almost everywhere, and equality is equivalent to $S_s(h)=A_s$. By \eqref{reserveprofile} this forces $d_1(h)=4/\pi$. After translation, $\int_0^{2\pi}(|\sin x|-h(x)\sin x)\dd x=0$, so $h$ is a translate of $g_*$. Conversely $g_*(2x)$ has distance one and attains equality. This proves sharpness.

It remains to pass from the profile estimate to the limiting supremum. Put $v=(N-t)/\sqrt t$ and $r=(N/t)^k$. After removal of the factor $\tfrac12\binom Kk$, the difference between the proposed maximum and the main term of \eqref{periodicformula} is
\[
 (1-r)M_k A_k+r M_k(A_k-S_k(g))+r d_1(g)^2 M_k(v).
\]
All three terms are nonnegative. Taking $g=g_*$ and $t=N+N^{3/4}$ makes the first and third tend to zero and the second vanish. Substituting $d_j(g_*)=4/(\pi j)$ for odd $j$ and zero otherwise proves \eqref{periodiclimit}, also for odd signs. This establishes the remaining assertion \eqref{eq:oddsharp} of Proposition~\ref{filtered}.

Suppose now that $t=t_N$ and $g=g_N$ give convergence to the limiting supremum. Each of the three terms in the last display must tend to zero. The first gives $t_N/N\to1$ and the second then gives $S_k(g_N)\to A_k$. By \eqref{periodicdeficit} and \eqref{reserveprofile} we have $\delta(g_N)\to0$ and $d_1(g_N)\to4/\pi$. The third term consequently gives $M_k((N-t_N)/\sqrt{t_N})\to0$. Since $M_k$ is nondecreasing and strictly positive at every finite point, its argument tends to $-\infty$. Using $t_N/N\to1$ once more gives the second condition in \eqref{periodiccond}.

Conversely, choose translates of $g_*$ realising the distances $\delta(g_N)$. The norm of the difference of the two vectors of Fourier coefficients at degree $j$ is at most $2\delta(g_N)$, by the integral formula for the coefficients and $\cos^2(jx)+\sin^2(jx)=1$. Taking norms and using translation invariance gives $|d_j(g_N)-d_j(g_*)|\le2\delta(g_N)$. The uniform tail bound for $S_k$ gives convergence of the whole sum. The other two conditions in \eqref{periodiccond} imply $r\to1$ and $v\to-\infty$, so \eqref{periodicformula} proves the assertion.
\end{proof}

\subsection*{Odd signs in the weak topology}
Let $\mathcal B$ be the set of real odd functions $f\in L^2(\gamma_1)$ with $|f|\le1$ almost everywhere, endowed with the relative weak topology. We identify $f$ with $F(u,x)=f(x_1)$. The signs in $\mathcal B$ are weakly dense. Indeed, given finitely many test functions, approximate their odd parts on the positive half-line in $L^2$ by simple functions on a common finite partition. On each cell $E$ choose a sign whose integral equals $\int_E f\dd\gamma_1$, which is possible since $\gamma_1$ has no atoms. Odd extension and the bound $\norm{f-g}_2\le2$ for the resulting sign $g$ give the assertion. Each Laurent coefficient of $(1-\chi)\HH_{F,P}$ depends continuously on finitely many Hermite coefficients of $f$. Consequently its tail norm is weakly lower semicontinuous, being the supremum of its finite partial sums of moduli.

Given $f\in\mathcal B$, one can even find an odd sign having the same Hermite coefficients as $f$ through any prescribed degree. This follows from the theorem of Dvoretzky, Wald and Wolfowitz \cite[Theorem~4]{DWW}, applied on the positive half-line with the two weights $(1\pm f)/2$ and the positive and negative parts of the odd Hermite polynomials as densities with respect to $\gamma_1$. It gives a partition into two sets on which we take the values $1$ and $-1$, respectively. Odd extension gives the assertion. Since $1-\chi$ is a Laurent polynomial, this also preserves any prescribed finite set of coefficients of $(1-\chi)\HH_{F,P}$ if sufficiently many Hermite coefficients are matched.

By Proposition~\ref{prop:energies} the estimate \eqref{eq:weighted} holds for every $P$ satisfying the assumptions of Theorem~\ref{localthm}. As the examples above are independent of the distinguished coordinate, \eqref{eq:oddsharp} and Proposition~\ref{periodicmax} hold in the same generality.

\subsection*{The rate for a fixed sign}
There is a restriction on how slowly $N^kT_N(F)$ can tend to zero. Indeed, writing $c_m=\coef m((1-\chi)\HH_{F,P})$, we obtain from \eqref{eq:weighted} that
\begin{equation}\label{eq:logsum}
 \sum_{N\ge1}\frac{N^kT_N(F)}{N}
 =\sum_{m\ge2}|c_m|\sum_{N=1}^{m-1}N^{k-1}
 \le\frac1k\sum_{m\ge2}m^k|c_m|<\infty .
\end{equation}
In the inequality we have compared the inner sum with the integral of $t^{k-1}$ over $[1,m]$. In particular, no $F$ can satisfy $N^kT_N(F)\ge1/\log(N+2)$ for all sufficiently large $N$. The situation changes if we ask for a lower bound along a subsequence.

\begin{corollary}[Almost arbitrarily slow convergence]\label{cor:slow}
Let $d\ge1$, $1\le k\le K$ and let $P$ satisfy the assumptions of Theorem~\ref{localthm}. For every sequence $\epsilon_N>0$ tending to zero there exists an odd function $f$ with $|f|=1$ almost everywhere such that, for $F(u,x)=f(x_1)$,
\begin{equation}\label{eq:slow}
 \limsup_{N\to\infty}\frac{N^kT_N(F)}{\epsilon_N}=\infty .
\end{equation}
For each such sequence the signs satisfying \eqref{eq:slow} form a dense $G_\delta$ in $\mathcal B$ in the relative weak topology of $L^2(\gamma_1)$.
\end{corollary}

\begin{proof}
The set $\mathcal B$ is weakly compact, being closed, convex and bounded in $L^2(\gamma_1)$. As we have seen, the odd signs are dense in $\mathcal B$. They form a $G_\delta$, since they constitute the intersection of the relatively weakly open sets $\{f\in\mathcal B:\norm f_2>1-1/j\}$, $j\ge1$.

For $N\ge1$ put
\[
 Q_N(f)=\frac{N^k}{\epsilon_N}
       \big(\coef m\big((1-\chi)\HH_{F,P}\big)\big)_{m>N}\in\ell^1 .
\]
For each positive integer $l$ the set $E_l=\{f\in\mathcal B:\sup_N\norm{Q_N(f)}_1\le l\}$ is relatively weakly closed by lower semicontinuity. Suppose that $E_l$ contains a relative weak neighbourhood of $f_0$. Then for some $0<\delta<1$ we have $(1-\delta)f_0\pm\delta f\in E_l$ for all $f\in\mathcal B$. Indeed, these functions belong to $\mathcal B$ by convexity, and a basic weak neighbourhood involves only finitely many test functionals, each bounded on $\mathcal B$.
For example, if the neighbourhood is given by $|\langle f-f_0,h_i\rangle|<\eta$ for a finite list of nonzero $h_i$, take $2\delta\max_i\|h_i\|_2<\eta$. In each degree the energy is the square of a linear functional. Applying the parallelogram identity in each degree and using the linearity of multiplication by $1-\chi$ gives
\[
 2\delta^2 Q_N(f)=Q_N((1-\delta)f_0+\delta f)+Q_N((1-\delta)f_0-\delta f)
                    -2(1-\delta)^2Q_N(f_0).
\]
This gives $\norm{Q_N(f)}_1\le2l/\delta^2$ for all $f\in\mathcal B$ and all $N$, contradicting \eqref{eq:oddsharp} since $\epsilon_N\to0$. Thus every $E_l$ has empty interior. By the Baire category theorem the intersection of the dense $G_\delta$ of signs with $\bigcap_{l\ge1}(\mathcal B\setminus E_l)$ is dense in $\mathcal B$. Since every individual $\norm{Q_N(f)}_1$ is finite, this intersection consists precisely of the signs satisfying \eqref{eq:slow}.
\end{proof}

The terminology is that of Deutsch and Hundal \cite{DHone,DHtwo} for sequences of linear operators. See also Aksoy and Almira \cite[Definition~4.1 and Remark~4.2]{AA}. Here we have used the quadratic identity in the proof to carry out the category argument within the ball $\mathcal B$.

Taking $\epsilon_N=1/\log(N+2)$ in Corollary~\ref{cor:slow} gives a single odd sign for which $N^kT_N(F)\log(N+2)$ is unbounded, whereas \eqref{eq:logsum} implies that its lower limit is zero. In particular, for this sign $T_N(F)$ fails to be $O(N^{-k-\delta})$ for every $\delta>0$.

\subsection*{Choice of the parameters}
We now return to \eqref{sign} and \eqref{p}. Throughout the rest of the proof we take
\[
 d=4,\qquad N=681,\qquad K=110,\qquad k=28,\qquad \tail=\tail_N .
\]
The optimal exponents in \eqref{twoparts} are $83$ and $28$. For Theorem~\ref{main} we need small explicit bounds at the single value $N=681$. We shall estimate both terms directly, without using the constants of Proposition~\ref{filtered}. For the first term we can use the coefficients of the product itself. For the second we shall choose a contour which follows a circle except near the real axis.

\subsection*{The term containing \texorpdfstring{$\chi$}{the cutoff}}
There are two different truncations in this calculation. To compute the coefficients of $\HH$ through degree $N$ we need only $C(a,b)$ with $a+b\le N$. To estimate the tail of $\chi\HH$ it is advantageous to retain further coefficients. In fact, the multiplication by $\chi$ is particularly effective for large $a$, whereas a large $b$ merely translates the coefficients of $\chi P^a$. We therefore keep more terms in the second index.

Put $B_*=1351$ and $\mathcal I=\{(a,b)\in\mathbb N_0^2:a\le N,\ a+b\le B_*\}$. Write
\[
 v_{am}=[z^m](\chi P^a),\qquad V_a=\sum_{m\in\mathbb Z}|v_{am}|,\qquad
 D_a^*=M(a)-\sum_{b=0}^{B_*-a}C(a,b)\quad (a\le N).
\]
Thus $D_a^*\ge0$ is the mass of the omitted part of row $a$. We have
\begin{equation}\label{mask}
 \tail(\chi\HH)\le
 \sum_{m>N}\left|\sum_{(a,b)\in\mathcal I}(-1)^b C(a,b)v_{a,m-b}\right|
 +\sum_{a=0}^N D_a^*V_a+V_{N+1}.
\end{equation}
Indeed, the inner sum is precisely the contribution of the retained indices to the coefficient of degree $m$. It vanishes for $m>B_*+2N+2K$, since $3a+b\le B_*+2N$ on $\mathcal I$. Each omitted term in row $a\le N$ contributes at most $C(a,b)V_a$ to the tail. For $a>N$ we have $V_a\le V_{N+1}$ by submultiplicativity and $\norm P_{\rm A}=1$. Summing and using $\sum_aM(a)\le1$ gives \eqref{mask}.

There is a useful monotonicity here. Moving any one summand from the omitted part of a row into the inner sum increases the first term by at most $C(a,b)V_a$, precisely the amount saved in the second term. This argument applies to any choice of finite sets of retained indices in the first $N+1$ rows. It concerns the exact coefficients. We account for the cost of computing the additional entries in the next section.

\subsection*{The term containing \texorpdfstring{$1-\chi$}{the complementary cutoff}}
The following estimate uses only the oddness of $F$ and the bound $|F|\le1$.
\begin{lemma}\label{compl}
For the five correlations $P(z),-z,-z,-z,-z$ we have
\[
                   \tail((1-\chi)\HH)<10^{-13}.
\]
\end{lemma}
\begin{proof}
Applying the complex Gaussian density argument of Section~\ref{local} to all five pairs, we obtain a holomorphic continuation of $\HH$ to the component containing the origin of the set $|\Re z|<1$, $|\Re P(z)|<1$, with
\begin{equation}\label{gauss}
                  |\HH(z)|\le G(P(z))G(z)^4 .
\end{equation}

Put $R=1.07$, $\alpha=9/10$, and consider the curve
\begin{equation}\label{curve}
 z=r_0 e^{\iu\theta},\qquad u=\sin^2\theta,\qquad
 r_0=\min\{(1-\alpha u)^{-1/2},R\}.
\end{equation}
The two radii agree at $u_0=(1-R^{-2})/\alpha$, where $0.14<u_0<0.141$. The choice of the variable radius will give the identity $1-r_0^{-2}=\alpha u$ near the two singularities.

On $|z|=R$ put $x=|\cos\theta|$, $A_0=pR+3qR^3$, $B_0=4qR^3$. Since $0<B_0<A_0$, maximising the cubic on the positive half-line gives
\[
 |\Re P(z)|=A_0x-B_0x^3\le\sqrt{4A_0^3/(27B_0)}<0.9 .
\]
The maximum principle gives the same bound on the disc. Since $|P(z)|\le R^3$, we get $G(P(z))<5$. For $z=re^{\iu\theta}$, $u>0$ and $1\le r\le r_0$, the inequality $r^2-1\le\alpha r^2 u$ implies $1-r^2(1-u)\ge(1-\alpha)r^2u$. Consequently
\[
 G(z)^4=\frac{(r^2-1)^2+4r^2u}{(1-r^2(1-u))^2}
       \le100\left(\alpha^2+\frac4{r^2u}\right)
       \le\frac{412}{\min\{u,u_0\}} .
\]

Write $L_0=(1-\chi)\HH$. To compute its coefficient of degree $m$, we integrate $L_0(z)z^{-m}\dd z/(2\pi\iu z)$ along \eqref{curve}. To justify this deformation, we first omit the angles within $\epsilon$ of a multiple of $\pi$ and join the two curves by radial segments. The estimates just proved place the intervening regions in the domain of holomorphy in \eqref{gauss}. At the unit circle the values agree with the absolutely convergent Laurent series by radial continuity. The radial segments have length $O(\epsilon^2)$. On them $|1-\chi|=O(\epsilon^{56})$ by the zeros at $\pm1$, and $|\HH|=O(\epsilon^{-2})$ by \eqref{gauss}. Thus their contributions tend to zero for each fixed $m$. The same bounds apply with $\epsilon$ replaced by the angular distance to the nearest multiple of $\pi$ on the new curve. Its integral therefore converges at both endpoints, and the omitted arcs of the unit circle give vanishing contributions by continuity.

To estimate the cutoff on the deformed contour we use
$|z\pm z^{-1}|^2=r_0^2+r_0^{-2}\pm2\cos(2\theta)$.
Hence
\[
 |X_0(z)|=1-u+w,\qquad |Y_0(z)|=u+w,\qquad
 w=\tfrac14(r_0-r_0^{-1})^2\le(r_0-1)^2 .
\]
For $u\ge u_0$ we have $r_0=R$ and $|1-\chi|\le(1+2w)^{110}\le(1+2\cdot0.07^2)^{110}<3$ by the binomial theorem. Hence $|L_0|<45000$. Only odd coefficients need be considered. Summing the geometric series, the absolute contributions of these arcs add up to at most
\[
                  45000\,\frac{R^{-683}}{1-R^{-2}}<4\cdot10^{-15}.
\]

Suppose next that $0<u<u_0$. Here $w=\alpha^2r_0^2u^2/4<0.24u^2$. In the complementary binomial sum, starting at index $28$, the ratio of successive absolute values is at most
\[
 \frac{82}{29}\frac{0.141+0.24\cdot0.141^2}{1-0.141}<\frac12 .
\]
Retaining the factor $|X_0|^{82}$ in the first term is useful. Indeed $|X_0|\le e^{-(1-0.24\cdot0.141)u}$, $|Y_0|\le u e^{0.24u}$ and $r_0^{-683}\le e^{-683\alpha u/2}$, whence
\[
 r_0^{-683}|1-\chi(z)|\le2\binom{110}{28}u^{28}e^{-379u}.
\]
The exponent in this estimate comes from
\[
 683\alpha/2+82(1-0.24\cdot0.141)-28\cdot0.24>379 .
\]
To estimate the length element on the variable-radius part, differentiate $\log r_0=-\tfrac12\log(1-\alpha\sin^2\theta)$. Thus
\[
 \left|\frac{\dd z}{z}\right|
 =\sqrt{1+\alpha^2r_0^4u(1-u)}\,\dd\theta
 \le\sqrt{1+\alpha^2 R^4u_0}\,\dd\theta<1.1\,\dd\theta .
\]
On each quadrant $|\dd u/\dd\theta|=2\sqrt{u(1-u)}$. With respect to $\dd\theta/(2\pi)$ the resulting density is $1/(\pi\sqrt{u(1-u)})\le0.35/\sqrt u$ on this range. Finally,
\[
 \sum_{j\ge0}r_0^{-683-2j}=\frac{r_0^{-683}}{\alpha u}.
\]
We may sum the nonnegative majorants before integrating. The power of $u$ left in the integral is $28-1-1-\tfrac12=51/2$, the losses coming from \eqref{gauss}, the geometric sum and the change of variables. Since $5\cdot412\cdot2\cdot1.1\cdot0.35/\alpha<1800$, the contribution is bounded by
\[
 1800\binom{110}{28}\int_0^\infty u^{51/2} e^{-379u}\dd u
 =1800\binom{110}{28}\frac{\sqrt\pi\,52!}{4^{26}26!\,379^{53/2}}
 <8\cdot10^{-14}.
\]
For the last comparison one may use $\sqrt\pi<1.78$ and $\sqrt{379}>19$. Adding the two estimates proves the lemma.
\end{proof}

\section{The finite calculation}\label{finite}

For the proof of Theorem~\ref{main} we need two arrays of rational numbers, denoted by $\widehat C(a,b)$ for $(a,b)\in\mathcal I$ and $\widehat M(a)$ for $a\le N$. Their construction is described in Section~\ref{sec:verify-hermite}, where we prove that the sums of the absolute errors are less than $2.9\cdot10^{-11}$ and $1.63\cdot10^{-11}$, respectively. We first explain how to deduce the theorem from these arrays. The accompanying programme \verify{} carries out both parts of the calculation. All decimals defining the rounding functions are exact.

As a check that the full row sums have been used, the programme verifies
\[
  0.00069976 < \sum_{a=0}^N \widehat M(a)
      -\sum_{a+b\le N}\widehat C(a,b) < 0.00069978 .
\]
The corresponding difference for the exact arrays is the mass of the indices $a\le N$, $a+b>N$ and differs from the computed value by less than $2\cdot10^{-9}$. The part with $N<a+b\le B_*$ enters the signed sum in \eqref{mask}. The remainder is charged through $D_a^*$.

\subsection*{Bounds on the real parts}
For each of our odd polynomials $Q(z)=\sum_j q_jz^j$ we check a bound of the form $|\Re Q(z)|<\eta$ on $|z|\le r_0$. The pairs $(r_0,\eta)$ used are $(1.07,0.9)$ for $P$ and $(1.003,1)$ for the $P_\nu$. By the maximum principle, oddness and the definition of $T_j$, it suffices to check
\[
                \left|\sum_j q_jr_0^j T_j(x)\right|<\eta
                        \qquad(0\le x\le1).
\]
On an interval $[t/m,(t+1)/m]$ we substitute $x=(t+y)/m$ and add the absolute values of the coefficients in $y$. If the sum is less than $\eta$, the estimate holds throughout the interval. Otherwise the interval is bisected. Starting with $[0,1]$, the routine \texttt{strip} verifies the inequalities by integer arithmetic after clearing denominators.
Here is the reduction to one real variable. On writing $z=r_0 e^{\iu\theta}$, the real part of $z^j$ is $r_0^j T_j(\cos\theta)$. The real part of $Q$ and its negative are harmonic, and the polynomial in $\cos\theta$ is odd. If $d_i$ is the coefficient of $x^i$ in this polynomial, the coefficient of $y^\ell$ on the indicated interval is
\[
 \sum_{i\ge\ell} d_i m^{-i}\binom i\ell t^{i-\ell}.
\]
Thus a single sum of absolute values controls the entire interval, including both endpoints. Its two halves have parameters $(2t,2m)$ and $(2t+1,2m)$.

\subsection*{The arcsine terms}
Fix $Q=P_\nu$ and put $R_*=1.003$. The branch of $\arcsin$ vanishing at zero is holomorphic on $|\Re w|<1$. Writing $\arcsin Q(z)=u+\iu v$, we have $|u|\le\pi/2$ and $\sinh^2v\le\sin^2u+\sinh^2v=|Q(z)|^2$. Since $\norm Q_{\rm A}\le1$ and $\deg Q\le31$, on $|z|\le R_*$ we have $|Q(z)|\le R_*^{31}<1.1$, so $|\AAp_Q(z)|<3$. By Cauchy's estimate,
\begin{equation}\label{arctail}
             \sum_{m>12287}|\coef{m}\AAp_Q|
                \le\frac{3R_*^{-12287}}{R_*-1}<4\cdot10^{-13}.
\end{equation}

To justify the bound on $u$, continue from the origin along the segment to $z$. A first point with $|u|=\pi/2$ would give $|\Re Q|=|\sin u|\cosh v\ge1$. Thus $|u|<\pi/2$, and $|v|\le|\sinh v|<1.1$. These bounds suffice for the constant $3$. Summing $3R_*^{-m}$ from $m=12288$ onwards gives precisely the majorant in \eqref{arctail}.
The preceding coefficients are computed without evaluating an inverse trigonometric function. Write $Q^2=\sum_{j\ge1}l_jz^{2j}$ and $f=(1-Q^2)^{-1/2}=\sum_{s\ge0}f_sz^{2s}$. Comparing coefficients in $2(1-Q^2)f'=(Q^2)'f$ gives
\[
 f_0=1,\qquad 2s f_s=\sum_{j=1}^s(2s-j)l_j f_{s-j}\quad(s\ge1).
\]
Indeed the coefficient of $z^{2s-1}$ in $2f'$ is $4sf_s$ and that in $2Q^2 f'+(Q^2)'f$ is $\sum_{j=1}^s(4(s-j)+2j)l_j f_{s-j}$. Dividing by two gives the recurrence.
It follows from $\AAp_Q'=2Q'f/\pi$ that
\[
             \coef{2s+1}\AAp_Q
                =\frac{2}{\pi(2s+1)}\sum_{j=0}^s(2j+1)q_{2j+1}f_{s-j}.
\]
We round each $f_s$ down once to a multiple of $\epsilon=10^{-36}$, writing $\widetilde f_s$ for the computed value. We have $\sum_j|l_j|\le\norm Q_{\rm A}^2\le1$. The sum of the moduli of the multipliers in the recurrence is therefore at most one, so that $|f_s|\le1$ by induction. Starting with $\widetilde f_0=f_0$, the same argument gives
\[
 |\widetilde f_s-f_s|
 \le\epsilon+\sum_{j=1}^s\left(1-\frac{j}{2s}\right)|l_j|\,|\widetilde f_{s-j}-f_{s-j}|
 \le\epsilon+(s-1)\epsilon=s\epsilon .
\]
In the last formula for $\coef{2s+1}\AAp_Q$ the weights $(2j+1)q_{2j+1}/(2s+1)$ have sum of moduli at most one. Replacing the $f_{s-j}$ thus costs at most $s\epsilon$ and leaves a weighted sum of modulus at most $1+s\epsilon$. The factor $2/\pi$ is computed to within $2\epsilon$ by the formula for $\pi$ in Section~\ref{sec:verify-hermite}. Including the last division, the error is bounded by
\[
 s\epsilon+2\epsilon(1+s\epsilon)+\epsilon\le(s+4)\epsilon
 \qquad(0\le s\le6143).
\]
The sum of these bounds is $\epsilon(6143\cdot6144/2+4\cdot6144)<10^{-26}$.

\subsection*{The principal term}
We use \eqref{hermite} in the form
\[
        \coef m\HH=\sum_{a+b\le m}(-1)^b C(a,b)\coef{m-b}P^a
                            \qquad(1\le m\le N).
\]
To compute \eqref{mask} we first use the integer polynomial
\[
 4^{110}z^{220}\chi(z)
    =\sum_{j=0}^{27}(-1)^j\binom{110}j(1+z^2)^{220-2j}(1-z^2)^{2j}.
\]
In particular $\norm\chi_{\rm A}<1.64$, as checked by summing the absolute values of its integer coefficients and dividing by $4^{110}$. Beginning with $1$ and $\chi$, we form the successive products with $P$ through exponent $682$, rounding down to multiples of $\epsilon$ after each multiplication and in the initial representation of $\chi$. There are at most $221+a$ coefficients of the appropriate parity at step $a$. Since $\norm P_{\rm A}=1$, the error of either product in coefficient norm is at most $683\cdot903\epsilon<10^{-29}$. This also bounds the error in each $V_a$.
For clarity, the powers in $\chi P^a$ range from $a-220$ to $3a+220$ in steps of two, giving $1+(2a+440)/2$ positions. Multiplication by $P$ has norm at most one in the coefficient norm. Hence each rounding contributes at most $903\epsilon$ to the error at any later stage, including the initial rounding at $a=0$. Passing to $V_a$ costs no further factor, by the reverse triangle inequality.

The programme checks that each computed array has sum norm below two. It forms products with the entries of these arrays exactly before the final divisions. The preceding errors in the powers and filtered powers therefore contribute less than $10^{-27}$ in each of the two calculations. In the case of \eqref{mask} this follows by bounding the absolute sum of the computed row deficits by four and including the last term $V_{N+1}$.

There is a further cancellation which we can use. Put
\[
 S_m=\sum_{(a,b)\in\mathcal I}(-1)^b C(a,b)v_{a,m-b},\qquad
 E=\sum_{a=0}^N D_a^*V_a+V_{N+1},\qquad
 A_{\nu m}=[z^m]\AAp_{P_\nu}.
\]
In the proof of \eqref{mask} we bounded the error of replacing the coefficients of $\chi\HH$ above degree $N$ by $S_m$ by $E$ in the sum norm. We may therefore make this replacement \emph{after} forming the mixture. More precisely, writing $c_m$ for its coefficients, we have
\begin{equation}\label{joint}
 \sum_{m>N}|c_m|
 \le \lambda E+\lambda\tail((1-\chi)\HH)
 +\sum_{m>N}\bigg|\lambda S_m+\sum_{\nu=1}^{67}\lambda_\nu A_{\nu m}\bigg|.
\end{equation}
Only the indices $683,685,\ldots,2933$ can contribute to the last sum through $S_m$, since $B_*+2N+2K=2933$. This is where the use of the signed coefficients in \eqref{mask} matters.
In detail, for $m>N$ put $R_m=[z^m](\chi\HH)-S_m$ and $U_m=[z^m]((1-\chi)\HH)$. Then
\[
 c_m=\left(\lambda S_m+\sum_\nu\lambda_\nu A_{\nu m}\right)+\lambda R_m+\lambda U_m .
\]
The proof of \eqref{mask} gives $\sum_{m>N}|R_m|\le E$ independently of any cancellation with the first parenthesis. Applying the triangle inequality to these three terms proves \eqref{joint}.

Write $e_a=\sum_{b=0}^{B_*-a}|\widehat C(a,b)-C(a,b)|$ and $f_a=|\widehat M(a)-M(a)|$. In estimating the error we first keep the powers of $P$ and their products with $\chi$ exact. The error in the first $N$ coefficients of $\HH$ is at most $\sum_a e_a$ in the sum norm since $\norm{P^a}_{\rm A}\le1$. In \eqref{joint} a single error in $C$ occurs twice. It affects both $S_m$ and the row deficit in $E$. By the triangle inequality the error in the sequence $(S_m)_{m>N}$ is at most $\sum_a V_a e_a$ and the error in $E$ is at most $\sum_a V_a(e_a+f_a)$. These bounds apply even if a computed deficit is negative.
Indeed, the error in one entry of row $a$, say $\xi$ in column $b$, adds $(-1)^b\xi v_{a,m-b}$ to the coefficient at $m$. Its cost over $m>N$ is at most $|\xi|V_a$. The same error subtracts $\xi$ from the deficit, whereas the error in $\widehat M(a)$ enters only the deficit. This explains the factor two multiplying $e_a$ below.

The factors $V_a$ soon become small. The computation of the filtered powers, with the error bound above, gives
\[
 V_{10}<0.30,\qquad V_{20}<0.055,\qquad V_{40}<0.0021.
\]
Since $V_{a+1}\le V_a$, we obtain
\begin{equation}\label{Vsum}
 \sum_{a=0}^{681} V_a
 <10\cdot1.64+10\cdot0.30+20\cdot0.055+642\cdot0.0021<25.
\end{equation}
In Section~\ref{sec:verify-hermite} we use this estimate to prove
\begin{equation}\label{weightederr}
                 \sum_{a=0}^{681} V_a(2e_a+f_a)<5.5\cdot10^{-11}.
\end{equation}
Allowing also for the rounding of the filtered powers, we may use $5.6\cdot10^{-11}$ in \eqref{joint} for the errors in $E$ and the sequence $(S_m)_{m>N}$ together. For the first $N$ coefficients of the mixture we may use $3\cdot10^{-11}$ by \eqref{eq:verified-CM}, including the final divisions and the rounding errors in the arcsine recurrence.

\begin{proof}[Proof of Theorem~\ref{main}]
Denote the computed quantities by hats and put
\[
 \widehat L=\sum_{m=N+1}^{12287}
 \bigg|\lambda\widehat S_m+\sum_{\nu=1}^{67}\lambda_\nu\widehat A_{\nu m}\bigg|.
\]
The final integer comparisons in \texttt{close\_bound} give
\begin{align*}
 \widehat c_1-\sum_{m=2}^N|\widehat c_m|&>0.5619247280695,\\
 \lambda\widehat E&<0.2285\cdot10^{-9},\qquad
 \widehat L<0.4415\cdot10^{-9}.
\end{align*}
Taking absolute values separately for the $67$ corrections would already cost more than $10^{-8}$. Even after adding the corrections to one another, including $\lambda\widehat S_m$ in the same sum instead of estimating it separately saves more than $6.28\cdot10^{-11}$ in the finite calculation.

For the comparisons in Section~\ref{scheme} the programme also checks
\[
  |\widehat b_1-0.5621146|<10^{-7},\quad
  |\widehat b_3-0.0001664|<10^{-7},\quad
  |\widehat b_5+0.00001823|<10^{-8},
\]
\[
  \widehat b_1-\sum_{m=2}^N|\widehat b_m|<0.561863016,\qquad
                   \sum_{m=3}^{31}|\widehat c_m|<10^{-14}.
\]
Allowing $3\cdot10^{-11}$ for the error in each coefficient vector in the sum norm gives the asserted estimates, in particular $\sum_{m=3}^{31}|c_m|<3.1\cdot10^{-11}$.

By Lemma~\ref{compl} the contribution of $(1-\chi)\HH$ above degree $N$ is less than $10^{-13}$. By \eqref{arctail} we may allow $5\cdot10^{-13}$ for the combined arcsine terms above degree $12287$ and the rounding errors in degrees $683$ through $12287$. As all the weights are positive and sum to one, \eqref{joint} and \eqref{variational} now give
\[
 \begin{aligned}
 K_G^{-1}&>0.5619247280695-(0.030+0.2285+0.056+0.0001+0.4415+0.0005)10^{-9}\\
         &=0.5619247273129 .
 \end{aligned}
\]
In units of $10^{-9}$ the first deduction bounds the error through degree $N$. The next two account for $\lambda\widehat E$ and for the errors in the omitted mass and in the signed sum, respectively. The fourth is the contour estimate, the fifth bounds $\widehat L$, and the last covers the remaining arcsine errors. Their sum is $0.7566$. For the inversion we round the lower bound down once more. The exact surplus in the product is
\[
 \frac{5619247273128\cdot177959778489-10^{24}}{10^{24}}=\frac{97020267949}{125\cdot10^{21}}>0 .
\]
Since $0.5619247273128\cdot1.77959778489>1$, the proof is complete.
\end{proof}

\section{Verification of the Hermite coefficients}\label{sec:verify-hermite}

We return to the arrays in \eqref{energies}. Throughout this section $r$ and $\Delta$ have the coefficients in Table~\ref{params} and we write $\gamma(t)=t+\Delta(t)$. The programme \verify{} computes rational arrays $\widehat C$ and $\widehat M$. The estimates we shall prove are
\begin{equation}\label{eq:verified-CM}
 \sum_{(a,b)\in\mathcal I}|C(a,b)-\widehat C(a,b)|<2.9\cdot10^{-11},\qquad
 \sum_{a=0}^N|M(a)-\widehat M(a)|<1.63\cdot10^{-11}.
\end{equation}
All the calculations in this section concern the function $F$ with the indicator of the box included. In particular there is no need to estimate the Hermite coefficients of a continuation of $F$ outside the box.

\subsection*{A Fourier series}
Write $\varphi(x)=(2\pi)^{-1/2}\exp(-x^2/2)$ and $S(x)=\sum_{\ell=1}^4 r(x_\ell)$. For $a\ge0$ put
\[
 s_j=(2j+1)\omega,\qquad
 U_{aj}=\frac{4}{\pi(2j+1)}\,e^{-s_j^2/2}\frac{s_j^a}{\sqrt{a!}}\qquad(j\ge0).
\]
For $x\in[-A,A]^4$ we have
\begin{equation}\label{eq:square-inner}
 q_a(x):=\E[F(W,x)h_a(W)]
  =\sum_{j\ge0} U_{aj}\sin\big(s_j\gamma(S(x))+a\pi/2\big).
\end{equation}
Indeed, the sine coefficients of $\operatorname{sign}(\sin t)$ in odd degrees $2j+1$ are $4/(\pi(2j+1))$ and all the other coefficients vanish. Its Fej\'er means are bounded by one and converge at every continuity point. For each fixed $x$, the variable $\omega(W+\gamma(S(x)))$ almost surely avoids the discontinuities. We may therefore take expectations by dominated convergence and use
$\E[e^{\iu sW}h_a(W)]=(\iu s)^a e^{-s^2/2}/\sqrt{a!}$. The resulting series is absolutely convergent. Outside the box we set $q_a=0$.
For completeness, the coefficient of $\sin(mt)$ for $m\ge1$ is $(2/\pi)\int_0^\pi\sin(mt)\dd t=2(1-(-1)^m)/(\pi m)$. The Gaussian identity follows by comparing coefficients of $y^a$ in
\[
 \E\big[e^{\iu sW}e^{yW-y^2/2}\big]=e^{-s^2/2}e^{\iu sy}.
\]
In each term we multiply by $e^{\iu s_j\gamma(S(x))}$ and take the imaginary part. This accounts for the shift $a\pi/2$ in \eqref{eq:square-inner}. Absolute convergence follows since $a$ is fixed and $s_j$ grows linearly with $j$.

Put $Z_a(s)=e^{-s^2/2}s^a/\sqrt{a!}$. We have $\sum_{a\ge0} Z_a(s)^2=1$ for real $s$, so $|Z_a(s)|\le1$. Only $j=0,\ldots,125$ will be retained. For $s\ge33$ the largest of the numbers $e^{-s^2/2}s^a/\sqrt{a!}$ with $0\le a\le N$ occurs at $a=N$. It is less than $10^{-20}$ at $s=33$, and its logarithmic derivative is $N/s-s<-12$. The numerical comparison at $33$ follows, for instance, from
\[
 10^{40}33^{2N}<N!\sum_{\ell=0}^{2000}\frac{1089^\ell}{\ell!}.
\]
In fact $Z_{a+1}(s)/Z_a(s)=s/\sqrt{a+1}>1$ in the indicated range of indices. Squaring the desired bound at $33$ reduces it to $10^{40}33^{2N}<N!e^{1089}$, for which the displayed sum is a lower estimate of the right-hand side. Since $s_{126}>33$ and $s_{j+1}-s_j>1/4$, the logarithmic derivative bound gives
\[
 \sum_{j\ge126} U_{aj}
 \le\frac{4\cdot10^{-20}}{253\pi}\sum_{\ell\ge0}e^{-3\ell}<10^{-21}.
\]
The norm of the discarded part of \eqref{eq:square-inner} in the direct sum of the $L^2$-spaces indexed by $a\le N$ is thus at most $\sqrt{682}\cdot10^{-21}<3\cdot10^{-20}$. By Parseval's identity $\sum_{a\le N}\norm{q_a}_2^2\le1$. For any two vectors $u,v$ in $\ell^2$,
\[
 \sum_j\big||u_j|^2-|v_j|^2\big|\le\norm{u-v}_2(\norm u_2+\norm v_2).
\]
We shall apply this estimate after two more approximations.

\subsection*{Returning to a sum of products}
The function $\gamma$ introduces a dependence on all four coordinates. To separate them again, put
\[
 R(z)=\sum_{h=1}^9 \beta_h(z^h-z^{-h}),\qquad
 V_j(z)=\sum_{m=0}^{22}\frac{(s_j/2)^m}{m!}R(z)^m
       =\sum_{t=-198}^{198}v_{jt}z^t .
\]
For $z=\exp(6\iu\omega S(x))$ we have $\tfrac12 R(z)=\iu\Delta(S(x))$. Writing $B=\sum_{h=1}^9|\beta_h|$, we have $33B<6/5$. For $j<126$ Taylor's theorem on the imaginary axis gives
\[
 \left|e^{\iu s_j\Delta(S(x))}-V_j(z)\right|
 \le\frac{(6/5)^{23}}{23!}<3\cdot10^{-21}.
\]
Since $\sum_{j<126}U_{aj}\le\sum_{j<126}4/(\pi(2j+1))<5$, the error of this replacement in the norm of the direct sum of the $L^2$-spaces indexed by $a\le N$ is below $5\cdot10^{-19}$.
Here the remainder estimate follows by integrating the $23$rd derivative of $v\mapsto e^{\iu v}$, which has modulus one on the real axis. The pointwise error in each row is at most $5\cdot3\cdot10^{-21}$. The box has Gaussian measure at most one, so passing to the direct sum costs at most $\sqrt{682}<27$.

We now take imaginary parts after multiplying $V_j(z)$ by $\iu^a\exp(\iu s_j S(x))$. For each pair $(j,t)$ put $l=j+3t$. If $l\ge0$ the term contributes $U_{aj}v_{jt}$ to the coefficient of $\sin(s_l S(x)+a\pi/2)$. If $l<0$ it contributes $(-1)^{a+1}U_{aj}v_{jt}$ to the coefficient with index $-1-l$, by the identity
\[
 \sin(-u+a\pi/2)=(-1)^{a+1}\sin(u+a\pi/2).
\]
In this way the sum becomes $\sum_{k=0}^{719} T_{ak}\sin(s_kS(x)+a\pi/2)$, with real coefficients $T_{ak}$ of either sign. The function is taken to be zero off the box. In particular every exponential in this sum is now a product of four one-variable functions.
Indeed, the frequency is $(2j+1+6t)\omega$ and $-594\le j+3t\le719$. Reflection sends the negative indices to $0,\ldots,593$. For either sign of the frequency we use $e^{\iu s_k S(x)}=\prod_{\ell=1}^4 e^{\iu s_k r(x_\ell)}$ after reflection.

Let $T'_{ak}$ be the rational coefficients computed by \texttt{transform} before its last rounding. As verified below, $\sum_k|T'_{ak}-T_{ak}|<2^{-150}$ for each $a\le N$. With denominator $2^{360}$ the script checks
\[
 \sum_{a=0}^N \left(\sum_{k=256}^{719}|T'_{ak}|\right)^2<10^{-24}.
\]
It follows that the functions $q_a^*$ obtained by summing with coefficients $T'_{ak}$ over $0\le k<256$ satisfy
\[
 \left(\sum_{a=0}^N \norm{q_a-q_a^*}_2^2\right)^{1/2}<1.1\cdot10^{-12}.
\]
Indeed the discarded rows cost less than $10^{-12}$ in this norm, and $3\cdot10^{-20}+5\cdot10^{-19}+27\cdot2^{-150}<10^{-13}$. We shall include the effect of replacing $T'$ by its stored values before passing to the squared coefficients.

\subsection*{Two finite sums}
For $0\le j<256$, $0\le b\le B_*$, and $0\le v\le511$ let
\[
 B_{jb}=2\int_0^A h_b(x)\varphi(x)
 \begin{cases}
  \cos(s_jr(x)) & \text{if $b$ is even},\\
  \sin(s_jr(x)) & \text{if $b$ is odd}
 \end{cases}
 \dd x,\qquad
 D_v=2\int_0^A \cos(2v\omega r(x))\varphi(x)\dd x.
\]
Let $C_*,M_*$ denote the arrays obtained from the $q_a^*$. For $(a,b)\in\mathcal I$ with $a+b$ odd,
\begin{equation}\label{eq:fourth-energy}
 C_*(a,b)=\sum_{j,k=0}^{255}T'_{aj}T'_{ak}[z^b]g_{jk}(z)^4,\qquad
 g_{jk}(z)=\sum_{n=0}^{B_*} B_{jn}B_{kn}z^n .
\end{equation}
To see this, integrate $\exp(\iu s_jr(x))$ against $h_n(x)\varphi(x)$ on $[-A,A]$. By parity the result is $B_{jn}$ for even $n$ and $\iu B_{jn}$ for odd $n$. In the product for a multi-index $\alpha$ the phase is $\iu^p$, where $p$ is the number of odd entries of $\alpha$. Taking the imaginary part after multiplication by $\iu^a$ gives zero if $a+|\alpha|$ is even, and a sign independent of $j$ otherwise. In particular $C_*(a,b)=0$ for even $a+b$.
More explicitly, when $a+b$ is odd, the coefficient at $\alpha$ with $|\alpha|=b$ is
\[
 \sin\big((a+p)\pi/2\big)\sum_{j=0}^{255}T'_{aj}\prod_{\ell=1}^4 B_{j,\alpha_\ell}.
\]
The cross term with ordered indices $(j,k)$ in the square involves
\[
 \sum_{\alpha_1+\cdots+\alpha_4=b}\prod_{\ell=1}^4 B_{j,\alpha_\ell}B_{k,\alpha_\ell}
 =[z^b]\left(\sum_{n=0}^{B_*} B_{jn}B_{kn}z^n\right)^4.
\]
The truncation at $B_*$ is exact since all four indices are nonnegative and $b\le B_*$. The sign disappears on squaring, which proves \eqref{eq:fourth-energy}.

On the other hand, Parseval's identity in the four variables $x$ gives $M_*(a)$ by integrating the square of the truncated series. Using the product formula for sines and independence, we obtain
\begin{equation}\label{eq:row-energy}
 M_*(a)=\tfrac12\sum_{j,k=0}^{255}T'_{aj}T'_{ak}
     \big(D_{|j-k|}^4-(-1)^a D_{j+k+1}^4\big).
\end{equation}
Indeed, twice the product of the two sines is
\[
 \cos\big(2(j-k)\omega S(x)\big)-(-1)^a\cos\big(2(j+k+1)\omega S(x)\big).
\]
The integral of $e^{2\iu v\omega r(x)}$ on $[-A,A]$ against the one-dimensional Gaussian measure is the real number $D_{|v|}$, by oddness of $r$. Taking the product of four such integrals and then its real part gives $D_{|v|}^4$. In particular the factor at $v=0$ is the Gaussian mass of the box.
In particular the sum over \emph{all} degrees in the four variables is available at the same time as the coefficients through degree $N$.

\subsection*{The quadrature error}
All the one-dimensional integrals are evaluated by the $48$-point Gauss--Legendre rule on each of $141$ subintervals of $[0,A]$. To specify the partition, consider an interval with centre $c$ and half-length $h$. Write
\[
 R=3h,\qquad d=\sum_{\ell=1}^{67}\frac{|r^{(\ell)}(c)|}{\ell!}R^\ell .
\]
Starting with $[0,A]$, we bisect each interval until $R\le1$ and $27R+135d\le43$. These tests are made with exact rational arithmetic. In \texttt{panels}, $c=At/m$, $h=A/m$. The integer coefficients of $10^{15}m^{67} r(A(t+y)/m)$ are obtained by translating the polynomial by $t$. The procedure counts $6768$ quadrature nodes.

We give a uniform bound on the disc $|z-c|\le R$. For real $x$ we have $|\varphi(x)h_n(x)|\le\sqrt{n+1}$, by integrating $(\varphi h_n)'=-\sqrt{n+1}\,\varphi h_{n+1}$ and using Cauchy--Schwarz. Also $h_n'=\sqrt n\,h_{n-1}$. Taylor expansion at $x=\Re z$ therefore gives, for $n\le B_*$,
\[
 |\varphi(z)h_n(z)|\le37\exp(R^2/2+37R).
\]
In detail, for $z=x+\iu y$ we have $|\varphi(z)|=\varphi(x)e^{y^2/2}$ and $h_n^{(\ell)}=\sqrt{n!/(n-\ell)!}\,h_{n-\ell}$ for $\ell\le n$. Hence
\[
 |\varphi(z)h_n(z)|
 \le e^{y^2/2}\sum_{\ell=0}^n
 \frac{|y|^\ell}{\ell!}\sqrt{\frac{n!}{(n-\ell)!}}\sqrt{n-\ell+1}
 \le 37e^{R^2/2}\sum_{\ell\ge0}\frac{(37R)^\ell}{\ell!}.
\]
In the first inequality we used
$|\varphi(x)h_m(x)|\le\sqrt{m+1}\int_x^\infty |h_{m+1}|\varphi\le\sqrt{m+1}$.
Since $|\Im r(z)|\le d$ and all frequencies are less than $135$, the product of $\varphi h_n$ with any of the trigonometric factors is bounded by $37e^{53.5}$ since $37R+135d\le43+10R\le53$. On the interval its Taylor polynomial of degree $95$ at $c$ has uniform error at most $37e^{53.5}(3/2)3^{-96}$ by Cauchy's estimate. The quadrature is exact on this polynomial and its positive weights add up to the length of the interval. Including the factor two in the integrals, the error in each $B_{jb}$ and $D_v$ is thus at most
\[
 4A\cdot37e^{53.5}\cdot(3/2)3^{-96}<10^{-19}.
\]
To see the factor $4A$, write $M=37e^{53.5}$. On one panel the remainder is bounded by $M\sum_{\ell\ge96}(h/R)^\ell=(3/2)M3^{-96}$. Both the integral and the quadrature sum of this remainder are bounded by the panel length times this number. Add the two bounds, sum the lengths to obtain $A$, and multiply by two for the passage from $[0,A]$ to $[-A,A]$.

\subsection*{Preparing the fixed-point data}
We record the numerical details to make \eqref{eq:verified-CM} reproducible without any assumptions on a floating-point library. The three units used for fixed-point arithmetic are $f=2^{-180}$, $g=2^{-960}$ and $\delta=2^{-60}$. We use floors for the fixed-point divisions. In the alternating series for the arctangents we round the magnitudes down before applying the signs. A rounded square root, computed by the integer square root of the integer part of the appropriately scaled radicand, has error at most one unit.

The following elementary estimates describe the Python part of \verify{}.
\begin{enumerate}
\item We compute $\pi$ using $16\arctan(1/5)-4\arctan(1/239)$ with $300$ terms and unit $g$. Each omitted alternating tail has modulus at most $5^{-601}/601<g$, so the total error is at most $20(300+1)g<2^{14}g$.

To compute $e^{-x}$, $0\le x\le545$, in unit $u=f$ or $g$, let $y$ be $x/1024$ rounded down. First compare the terms of the Taylor polynomial of degree $200$ at this same $y$. Their errors $d_j$ satisfy
\[
 d_0=0,\qquad d_j\le(y/j)d_{j-1}+u\le(545/1024)d_{j-1}+u .
\]
Thus $d_j\le u/(1-545/1024)<3u$. A zero term in the recurrence would give only zeros thereafter, so stopping at that point has no effect. The Taylor remainder is at most $(545/1024)^{201}/201!<g$ and replacing $x/1024$ by $y$ costs at most $u$ by the mean value theorem. The total error before squaring is at most $(200\cdot3+1+1)u<610u$. At each squaring an error $e<1$ increases to at most $(2+e)e+u\le3e+u$, since the exact value is at most one. After ten squarings the bound is
\[
 \big(610\cdot3^{10}+(3^{10}-1)/2\big)u<2^{30}u .
\]
The same calculation bounds each intermediate error by a number less than one. For sine and cosine at an argument of modulus at most two we take the Taylor terms through degree $80$ in unit $f$. Here $d_1\le f$, $d_2\le2f$, and $d_j\le(2/3)d_{j-1}+f$ for $j\ge3$, so $4f$ suffices for each term. Also $2^{81}/81!<f$.
\item The zeros of the Legendre polynomial $P_{48}$ on $[-1,1]$ are bracketed by sign tests on integers. Cosine approximations merely suggest starting intervals. The final $48$ disjoint intervals have length $f$. At a zero $z$ the weight is
\[
  \frac{2(1-z^2)}{48^2P_{47}(z)^2}.
\]
The value of $P_{47}$ at the lower endpoint, rounded with error at most $f$, is checked to have modulus greater than $10^{-3}$. Since $\max_{[-1,1]}|P_{47}'|\le47^2$ by Markov's inequality, the denominator factor $|P_{47}|$ stays above $0.0009$. The errors in $z$ and in $P_{47}(z)$ are at most $f$ and $(47^2+1)f$, respectively. By the mean value theorem, including one last division, the error in the weight is at most
\[
   \left(1+\frac{4}{48^2(0.0009)^2}+\frac{4\cdot2210}{48^2(0.0009)^3}\right)f
       <2^{33}f.
\]
After rescaling, node errors in $[0,A]$ are below $20f$ and weight errors below $2^{48}f$.
\item Before final storage, the $U_{aj}$ are evaluated in unit $g$. Starting from $a=0$, the recurrence is multiplication by $s_j/\sqrt{a+1}$. Errors in $s_j$ are at most $2^{19}g$ and the computed quantities are bounded by two. The initial error is at most $2^{35}g$ by the preceding exponential estimate, and each step adds at most $2^{35}g$ to the propagated error. For a product of $m\le681$ consecutive exact multipliers we have
\[
 \prod_{h=1}^m\frac{s_j}{\sqrt{k+h}}\le\frac{33^m}{\sqrt{m!}}
 \le\frac{33^{681}}{\sqrt{681!}}<2^{719}.
\]
In the second inequality we used $33>\sqrt{681}$, and the last comparison is the integer inequality $33^{1362}<2^{1438}\cdot681!$. Thus the error before storage is at most $682\cdot2^{35+719}g<f$.
\item At the rounded nodes $x$, the three-term recurrence for $h_b(x)$ uses unit $g$ and the factors $1/\sqrt b$, $\sqrt{(b-1)/b}$. The script checks $|h_b^{\rm calc}(x)|<2^{32}$. Consequently each step contributes at most $2^{40}g$ to the error, and increases the maximum preceding error by a factor at most $1+A/\sqrt b$. The product of these factors is at most $\exp(2A\sqrt{1351})<2^{776}$. Thus the error in the value at the rounded node is less than $2^{-130}$.
Indeed, if $E_b$ is the largest error through degree $b$, the recurrence for the exact values at the rounded node gives
\[
 E_b\le(1+A/\sqrt b)E_{b-1}+2^{40}g .
\]
Since $\log(1+t)\le t$ for $t\ge0$ and $\sum_{b=1}^{1351}b^{-1/2}\le\int_0^{1351}t^{-1/2}\dd t$, any product of consecutive multipliers is at most $e^{2A\sqrt{1351}}$. Summing the propagated local errors gives $1352\cdot 2^{40+776}g<2^{-130}$.

For the weighted nodes we store $2w\varphi(x)h_b(x)$, with $w$ the rescaled quadrature weight. The Gaussian factor $2\varphi(x)$ is evaluated in unit $f$ with error below $2^{35}f$, using the integer square root for $\sqrt{2/\pi}$. The effect of node displacement on $\varphi h_b$ is below $20\cdot 37^2f$ by its derivative formula. The multiplication of $w$ by the Gaussian factor entails one further rounding. Using $w<1$, $2\varphi<1$ and the checked bound on the Hermite values, the error before storage is bounded by
\[
 (2^{35}+2^{48}+1)2^{32}f + 2^{-130}+40\cdot37^2f <2^{-90}.
\]
\item For the phases we use $y=x/A$ rounded separately so that the error in $y$ is below $2f$. The monomial coefficients of $10^{15}r(Ay)$ are integers. Horner evaluation in unit $f$ makes at most $68f$ error in this scaled polynomial at the rounded argument, since $|y|\le1$. The sum of the absolute Chebyshev coefficients is below nine ($8.093418942174842$ exactly). By Markov's inequality the derivative of $r(Ay)$ has modulus at most $9\cdot67^2$ on $[-1,1]$. Thus the components of both $e^{\iu\omega r(x)}$ and its square are evaluated to within $2^{-100}$ before storage.
\end{enumerate}
The $U_{aj}$ are first rounded down to unit $f$, giving errors at most $2f$. To justify the remaining calculation in \texttt{transform}, write $J=10^{15}$. The powers of the Laurent polynomial $JR$ are computed exactly as integer Laurent polynomials. Let $\widehat s_j$ denote the frequency used in this calculation, with $|\widehat s_j-s_j|<2f$. On $[0,33]$ the derivative with respect to the frequency of the polynomial defining $V_j$, in coefficient norm, is bounded by $Be^{33B}<1$. Thus replacing the frequency costs less than $2f$. For each $m$ the factor $(\widehat s_j/2)^m/m!$ is rounded down to unit $f$. Multiplication by $R^m$ increases its error by at most a factor $(2B)^m\le1$. In dividing the resulting coefficients of the scaled powers by $J^m$ the script rounds down to the same unit, once for each of at most $18m+1$ coefficients. Hence the error in $V_j$ in coefficient norm is bounded by
\[
 \bigg(2+\sum_{m=0}^{22}(1+18m+1)\bigg)f<5000f.
\]
The script checks that the computed polynomial has coefficient norm less than four. Multiplication by the initial approximations to $U_{aj}$, reflection of the indices and summation over $j$ are carried out exactly with unit $f^2$. The resulting error in a row of $T'$ in coefficient norm is at most
\[
 126\cdot2f\cdot4+5\cdot5000f<2^{-150},
\]
as asserted. The retained $T'_{ak}$ are rounded down to unit $\delta$ and stored in the array named \texttt{U} in the C++ part of the verifier. Their stored values are denoted by $\widetilde T_{ak}$. Each stored input, including each real and imaginary component of the two phases, has error at most $2\delta$.

\subsection*{The final summations}
We use common bounds for this calculation and the independent one in Appendix~\ref{second}. Both use the same unit $\delta=2^{-60}$, forming dot products in double-width integers before rounding. For a weighted Hermite value and for each component of the initial phases the error before storage is less than $2^{-90}$. Including the final division, the error is therefore at most $1.001\delta$.

In the first calculation we start from the first phase or from $1$ and multiply by the stored second phase at most $512$ times. In the second we multiply by the stored first phase at most $1024$ times. As long as the preceding computed modulus is at most $1.001$, each step adds at most $(1.001^2+1)\sqrt2\,\delta<3\delta$ to the absolute error. Indeed, multiplication of the previous error by the exact phase preserves its modulus. The two remaining errors come from storing the multiplier and rounding the complex product. Including the initial error we get less than $3076\delta$. This proves the modulus bound by induction.

For each Hermite degree the sum of the absolute stored weights is checked to be below two. We first replace the weights, keeping the exact phases, and then replace the phases. Allowing for the larger number of nodes and the larger quadrature error of the two rules, each computed entry of $B$ and $D$ consequently has error at most
\[
 10^{-16}+(1.001\cdot11808+2\cdot3076+1)\delta<1.65\cdot10^{-14}.
\]
Write $B_j=(B_{jb})_{b=0}^{B_*}$ and denote the computed vector by $\widetilde B_j$. By Bessel's inequality applied to the complex exponential restricted to $[-A,A]$ we have $\norm{B_j}_2\le1$. Since $\sqrt{1352}<37$, it follows that $\norm{B_j-\widetilde B_j}_2<6.11\cdot10^{-13}$.

\emph{Estimating before squaring.}
Consider the functions $\widetilde q_a$ obtained by replacing $T'_{aj}$ by $\widetilde T_{aj}$ in $q_a^*$. Their distance from the $q_a$ in the direct sum norm is at most
\[
 1.1\cdot10^{-12}+27\cdot256\cdot2\delta<1.12\cdot10^{-12},
\]
since $\sqrt{682}<27$. Passing to squared norms costs at most $1.12\cdot10^{-12}(2+1.12\cdot10^{-12})<2.3\cdot10^{-12}$ in the sum of the absolute errors for $M$. Here the factors $D_v$ in \eqref{eq:row-energy} are still exact.

For $C$ we can also include the error in $B$ before squaring. For each $a$ let $J_a$ retain the coordinates with $|\alpha|\le B_*-a$ in the fourfold Euclidean tensor product and multiply them by $\sin((a+p(\alpha))\pi/2)$, where $p(\alpha)$ counts the odd entries of $\alpha$. This is a contraction. By the calculation leading to \eqref{eq:fourth-energy} the retained Hermite coefficients of $\widetilde q_a$ form the vector
\[
 J_a\sum_{j=0}^{255}\widetilde T_{aj} B_j^{\otimes4}.
\]
Replacing $B_j$ by $\widetilde B_j$ in this expression changes the tensor in each summand by less than $4.001\cdot6.11\cdot10^{-13}$ in norm, by replacing its four factors one at a time. Both programmes check
\[
 \sum_{a=0}^N\bigg(\sum_{j=0}^{255}|\widetilde T_{aj}|\bigg)^2<6.14<2.5^2 .
\]
For the tensor estimate just used, put $x=\widetilde B_j$, $y=B_j$ and $\eta_0=6.11\cdot10^{-13}$. The identity
\[
 x^{\otimes4}-y^{\otimes4}=
 \sum_{i=0}^3 x^{\otimes i}\otimes(x-y)\otimes y^{\otimes(3-i)}
\]
bounds the norm by $4(1+\eta_0)^3\eta_0<4.001\eta_0$. Multiplying by the absolute row sum of $\widetilde T$ and taking the Euclidean norm in $a$ now costs a factor less than $2.5$.
Thus, in the direct sum over $a$, the distance from the retained coefficients of the original functions $q_a$ is less than
\[
 1.12\cdot10^{-12}+2.5\cdot4.001\cdot6.11\cdot10^{-13}<7.25\cdot10^{-12}.
\]
By the inequality for squares, the sum of the absolute errors in the squared coefficients is less than $7.25\cdot10^{-12}(2+7.25\cdot10^{-12})<14.6\cdot10^{-12}$. Grouping by total degree cannot increase this sum. Expanding these squares gives precisely \eqref{eq:fourth-energy} with the stored entries of $T$ and $B$, all subsequent operations being exact so far.

\emph{Rounding the products.}
Let $W_{ajk}$ be the product $\widetilde T_{aj}\widetilde T_{ak}$ rounded to unit $\delta$. Put
\[
 r_a=\sum_{j,k}|\widetilde T_{aj}\widetilde T_{ak}-W_{ajk}|,\qquad
 w_a=\sum_{j,k}|W_{ajk}|.
\]
These sums are over ordered pairs, including products that round to zero. The first programme rounds down, so for integers $x=2^{60}\widetilde T_{aj}$ and $y=2^{60}\widetilde T_{ak}$ the contribution to $2^{120}r_a$ is the least nonnegative remainder of $xy$ modulo $2^{60}$. In the second programme, which rounds to nearest, we take the distance to the nearest multiple of $2^{60}$. Computing the sums in integers gives in both cases
\[
 \sum_a r_a<1.34\cdot10^{-11},\qquad \max_a r_a<2.6\cdot10^{-14},\qquad
 \sum_a w_a\le6.14+\sum_a r_a<6.15.
\]
The first programme uses symmetry in $j,k$, doubling the already rounded product for $j<k$.

With the stored $B$ the polynomial $g_{jk}$ has coefficient norm at most $1.001$ by Cauchy--Schwarz. Its fourth power has norm less than $1.005$, which also bounds the exact scalar factor in \eqref{eq:row-energy}, including the factor $1/2$. The loss from rounding the products of the entries of $\widetilde T$ is therefore at most $1.005r_a$ in row $a$.

Rounding the coefficients of $g_{jk}$ costs at most $1352\delta$ in coefficient norm. Each of the two squarings, dropping terms above the required degree, replaces an error bound $e$ by $2.01e+1352\delta$. Indeed the sum of the norms of the two factors being compared at either stage is below $2.01$, by the bound $1.001$ and the preceding error. This gives less than $9\cdot10^{-15}$ after two squarings. For $D_v^4$ the initial error is at most $1.65\cdot10^{-14}$ and we apply $e\mapsto(2+e)e+\delta$ twice. This gives less than $7\cdot10^{-14}$, also for the half-sum or half-difference.
For example, writing $p,q$ for two inputs to one squaring, we use $p^2-q^2=(p-q)(p+q)$ and the fact that discarding coefficients is a contraction. Thus after the two squarings the polynomial error is bounded by
\[
 \big(2.01^2+2.01+1\big)1352\delta<9\cdot10^{-15}.
\]
For the scalar fourth power the first squaring gives an error below $3.301\cdot10^{-14}$ and the second one below $6.603\cdot10^{-14}$. Averaging two such errors with either relative sign preserves the bound.

Let $u_a$ denote the error in row $a$ estimated before rounding the products. Write $U$ for an upper bound on $\sum_a u_a$, $n$ for the maximum number of final divisions per row and $h$ for the error in the factor multiplying $W_{ajk}$. We have proved that we may take
\[
 (U,n,h)=
 \begin{cases}
 (14.6\cdot10^{-12},1352,9\cdot10^{-15})&\text{for }C,\\
 (2.3\cdot10^{-12},1,7\cdot10^{-14})&\text{for }M .
 \end{cases}
\]
The row error, $e_a$ or $f_a$ as appropriate, is at most $u_a+1.005r_a+w_a h+n\delta$. Summing gives
\[
 U+1.005\cdot1.34\cdot10^{-11}+6.15h+682n\delta
 <\begin{cases}2.9\cdot10^{-11}&\text{for }C,\\1.63\cdot10^{-11}&\text{for }M.\end{cases}
\]
This proves \eqref{eq:verified-CM}. Multiplying the row estimate by $V_a$ before summing and using \eqref{Vsum} gives
\[
 1.64(U+6.15h)+25(1.005\cdot2.6\cdot10^{-14}+n\delta)
 <\begin{cases}24.8\cdot10^{-12}&\text{for }C,\\5.2\cdot10^{-12}&\text{for }M.\end{cases}
\]
Since $2\cdot24.8+5.2=54.8$, this proves \eqref{weightederr}.
For clarity, we used two different estimates in this last summation. The terms involving $u_a$ and $w_a$ are controlled by their sums, whereas for $r_a$ and the final divisions we use a bound in each row. Thus
\[
 \sum_a V_a(u_a+w_a h)\le(\max_a V_a)(U+6.15h),\qquad
 \sum_a V_a(1.005r_a+n\delta)\le(1.005\max_a r_a+n\delta)\sum_a V_a .
\]
In units of $10^{-12}$, substitution gives upper bounds $28.923$ and $16.199$ for the unweighted sums for $C$ and $M$, respectively, and $24.718$ and $5.132$ for the weighted sums. We have rounded each of these four numbers upwards.

We conclude with two details concerning the integer arithmetic. For fixed $j,k$, if $a_0$ is the first index at which the product of the two stored entries rounds to a nonzero number, we only need degrees through $B_*-a_0$ in the two squarings. Truncation at this degree commutes with both multiplications modulo $z^{B_*-a_0+1}$.

After division by the scale, the signed $64$-bit storage has range $[-8,8)$ and the signed $128$-bit product accumulators have range $[-128,128)$. The stored data are below $7$ in modulus. The absolute sums in partial dot products are below four, by the weight and phase bounds. The coefficient norm of the computed $g_{jk}$ is at most $1.001+1352\delta$, so the absolute sums at either convolution are below $1.005$. The rounded ordered products have total absolute mass below eight. The final accumulations are consequently bounded by $8\cdot3=24$ even before division by two in \eqref{eq:row-energy}. The programme also checks narrowing conversions and compiles with signed overflow trapping enabled.

\appendix
\section{A second verification of the finite estimates}\label{second}
The second programme, \replay{}, takes as inputs the same cubic, weight and two parameter tables. It uses the identities \eqref{hermite}, \eqref{eq:square-inner}, \eqref{eq:fourth-energy} and \eqref{eq:row-energy}, and the same analytic tail estimates. It replaces the Taylor expansion of the phase by a discrete Fourier transform and the Gauss--Legendre rule by a Fej\'er rule on a different partition. It also uses different recurrences for the Hermite polynomials and different integer arithmetic for the final sums. No array computed by the first programme is needed. A comparison of the two arrays is possible after all the estimates have been verified.

\subsection*{Discrete Fourier projection}
Put $\psi(\theta)=\sum_{h=1}^9\beta_h\sin(h\theta)$, so $\Delta(s)=\psi(6\omega s)$. For $j<126$ the new approximations to the Fourier coefficients are
\[
  v^{\rm disc}_{jt}=\frac1{384}\sum_{\ell=0}^{383}
    \cos\big(s_j\psi(\theta_\ell)-t\theta_\ell\big),\qquad
  \theta_\ell=\frac{2\pi\ell}{384},\quad -180\le t\le180 .
\]
The corresponding complex coefficients are real by conjugate symmetry. The Taylor polynomial of degree 20 for $\exp(\iu s_j\psi)$ is supported on the frequencies $-180,\ldots,180$. As $384>360$, discrete Fourier projection recovers this polynomial exactly. Its uniform difference from the exponential is at most $1.2^{21}/21!<10^{-18}$. Each sampled coefficient consequently differs from that of the polynomial by at most $10^{-18}$. The uniform error is counted once for the function and once for each of the 361 coefficients.
To check the absence of aliasing, let $P_{20}(\theta)=\sum_{|q|\le180}p_q e^{\iu q\theta}$ denote the polynomial just used. Then
\[
 \frac1{384}\sum_{\ell=0}^{383}P_{20}(\theta_\ell)e^{-\iu t\theta_\ell}
 =\sum_{|q|\le180}p_q\mathbf1_{\{384\mid q-t\}}=p_t .
\]
The first equality follows by summing a geometric progression and the second from $|q-t|\le360$. Replacing $P_{20}$ by the exponential in the average therefore costs at most their uniform distance, separately for each $t$. To reconstruct the function we sum these errors and add the original uniform distance.

Write $\eta=2^{-160}$ and $\delta'=2^{-60}$. The programme drops computed coefficients of modulus at most $10^{-26}$. Allowing $2^{20}\eta$ per Fourier coefficient for arithmetic, as justified below, the uniform error is at most
\[
 362\cdot10^{-18}+361(10^{-26}+2^{20}\eta)<4\cdot10^{-16}.
\]
The signed modes $2j+1+6t$ are reflected as in Section~\ref{sec:verify-hermite}. The largest retained or discarded positive mode in this finite sum is 1331. Multiplication by $U_{aj}$ and summation over $j$ cost a factor at most five. The error from approximating the $U_{aj}$ is bounded by $126\cdot4\cdot2^{11}\eta$, as the computed Fourier coefficient norm is checked to be below four for each $j$. Together these errors cost less than $5.3\cdot10^{-14}$ in the direct sum norm. Before rounding to $\delta'$, the sum of the squares over $a$ of the absolute row sums for $256\le k\le665$ is $5.29715\cdot10^{-25}$ rounded upwards. We combine this estimate with the initial omission of $j\ge126$ below, before squaring.
Indeed $2\cdot125+1+6\cdot180=1331=2\cdot665+1$. The direct sum estimate before discarding the modes above $255$ is
\[
 \sqrt{682}\big(5\cdot4\cdot10^{-16}+126\cdot4\cdot2^{11}\eta\big)
 <5.3\cdot10^{-14}.
\]
Here we use $\sqrt{682}<26.12$.

\subsection*{An independent quadrature}
For $n=96$ take $\alpha_i=(2i+1)\pi/(2n)$, $0\le i<n$, and use the Fej\'er rule of the first kind on $[-1,1]$ with nodes $\cos\alpha_i$ and weights
\[
 w_i=\frac2n\left(1-2\sum_{k=1}^{47}\frac{\cos(2k\alpha_i)}{4k^2-1}\right).
\]
The weights are positive since $2/(4k^2-1)=1/(2k-1)-1/(2k+1)$ and the sum of these differences is $1-1/95$. To check exactness we first show that $\sum_i\cos(m\alpha_i)=0$ for $1\le m<2n$.
In detail, for odd $m$ the nodes with angles $\alpha$ and $\pi-\alpha$ cancel in the cosine sum. For nonzero even $m<2n$ the ratio $e^{\iu m\pi/n}$ has $n$th power one and differs from one. The product formula consequently gives
\[
 \sum_{i=0}^{n-1}\cos(j\alpha_i)\cos(2k\alpha_i)=\tfrac n2\mathbf1_{\{j=2k\}}
 \qquad(1\le j<96,\ 1\le k\le47).
\]
The rule therefore gives $2$ on $T_0$ and zero on odd $T_j$ of degree less than $96$. For $j=2k$ the weight formula gives $-2/(4k^2-1)$. This agrees with $\int_0^\pi\cos(2k\alpha)\sin\alpha\dd\alpha$, by writing the integrand as the half-difference of the sines of $(2k+1)\alpha$ and $(2k-1)\alpha$. The $T_j$ of degrees $0$ through $95$ form a basis, which proves exactness for every polynomial used in the Taylor estimate.

On the interval with centre $At/m$ and half-length $A/m$ we put $R=3A/m$. The sum $d$ of the absolute nonconstant coefficients of $r(A(t+3z)/m)$ is computed by the binomial theorem. The Chebyshev-to-monomial conversion here uses the explicit formula
\[
 \coef{j-2l}T_j=(-1)^l2^{j-2l-1}\frac{j}{j-l}\binom{j-l}{l}\quad(j\text{ odd}).
\]
The independent bisection requires $m\ge32$ and $27R+135d\le50$, giving 123 panels and 11808 nodes. Hence $37R+135d\le50+10R\le60$. The same complex Taylor argument as above now gives $4A\cdot37 e^{60.5}(3/2)3^{-96}<10^{-16}$ for the quadrature error in any one entry of $B$ or $D$.

\subsection*{Precision of the independent inputs}
We use $\pi=4(\arctan(1/2)+\arctan(1/3))$. Consecutive alternating sums bracket $\pi$ in the same interval of width $\eta$ between consecutive grid points. The following bounds refer to the arithmetic in \replay{}.

\begin{enumerate}
\item The Taylor recurrence in \texttt{cis} uses 96 degrees at a given rational argument of modulus at most four. Each one-unit error propagates over $j$ subsequent steps by at most $4^j/j!$. Thus the error in a term is at most $e^4\eta$, and $4^{97}/97!<\eta$. Including the argument of a root of unity, the component error is less than $2^{14}\eta$. This gives less than $2^9\eta$ error per Fej\'er weight by its formula. For the discrete Fourier transform, the $\psi$ sample errors are less than $2^{10}\eta$ since $\sum|\beta_h|<1.2/33$. The components of the exponentials then have errors below $2^{17}\eta$. Computing the real part of each average of products and rounding once costs less than $2^{20}\eta$ in total per coefficient.
For the weight estimate, the sum of the coefficients $2/(4k^2-1)$ is less than one, and there are $47$ divisions inside the parentheses and one outside. The error in units of $\eta$ is therefore at most $2(2^{14}+47)/96+1<2^9$. For a sample of $\psi$ the corresponding bound is $2^{14}\sum_h|\beta_h|+1<2^{10}$. Multiplication by the frequency costs at most a factor $33$ on this error. The frequency error itself is at most $12\eta$ and $|\psi|\le\sum_h|\beta_h|<1$. Including a division and the error in the trigonometric functions gives $(33\cdot2^{10}+12+1+2^{14})\eta<2^{17}\eta$. For the final real part we sum two real products. In each, replacing first one factor and then the other costs at most $(2^{17}+2\cdot2^{14})\eta$, since the exact factors have modulus at most one and the approximate factors have modulus below two.

\item For $0\le x\le545$ the exponential routine divides by $1024$, uses 240 degrees and squares ten times. In units $u=2^{-1100}$ or $\eta$ the initial error is at most $723u$ by the same contraction of successive terms as before, using $1/241!<2^{-1100}$. Ten applications of $e\mapsto3e+u$ give less than $2^{26}u$.

\item First evaluate $Z_a$ at the \emph{rounded} frequency $\widehat s_j$. Its square divided by two is exactly representable at precision $2^{-1100}$. The recurrence multiplying by $\widehat s_j/\sqrt{a+1}$ has local error at most $67\cdot2^{-1100}$ because the approximate magnitudes stay below two. The propagated error is at most $682\cdot2^{26+719-1100}<2^{-345}$. The perturbation of the frequency must be estimated separately. Since $Z_a'=\sqrt a\, Z_{a-1}-sZ_a$, omitting the first term for $a=0$, one has $|Z_a'|\le60$ on $[0,33]$. Thus $|\widehat s_j-s_j|<12\eta$ gives less than $2^{11}\eta$ error in each $U_{aj}$ including the prefactor and last division.

\item The errors at the normalised and rescaled nodes are below $2^{10}\eta$ and $2^{13}\eta$, respectively, using $m\ge32$. For evaluation of $r$, the recurrence for $T_j$ at a fixed rounded argument propagates a local error for $l$ further steps by the Chebyshev polynomial of the second kind of degree $l$. Its modulus on the real interval is at most $l+1$, by the sine quotient formula. The total is bounded by $j(j-1)\eta/2$. Allowing also for node displacement by Markov's inequality gives $9\cdot67^2(2^{10}+1)\eta<2^{26}\eta$ for $r$. Hence the two components of the first phase are within $2^{27}\eta$ before storage.
To see the propagation rule, let $p_\ell$ be the response to a single unit error after $\ell$ further steps at argument $y$. Then $p_0=1$, $p_1=2y$ and $p_{\ell+1}=2yp_\ell-p_{\ell-1}$. For $y=\cos\theta$ this gives $p_\ell=\sin((\ell+1)\theta)/\sin\theta$, with endpoint values by continuity. The quotient is a sum of $\ell+1$ complex numbers of modulus one. Errors start at degree two, so summing their bounds through degree $j$ gives $1+2+\cdots+(j-1)$ in units of $\eta$.

\item For the Hermite recurrence put $e_b=\lfloor\log_2\sqrt{b!}\rfloor$ and let $d_b$ be the unnormalised probabilists' Hermite polynomial divided by $2^{e_b}$. At a rounded node $x$ use $d_0=1$, $d_1=x$ and
\[
 d_b=2^{e_{b-1}-e_b}\big(xd_{b-1}-(b-1)2^{e_{b-2}-e_{b-1}}d_{b-2}\big).
\]
There is one floor to a multiple of $2^{-960}$ per step. After multiplication by the exact $2^{e_b}/\sqrt{b!}\le1$, this is the normalised recurrence with local error at most $2^{-960}$. Its total error is at most $1352\cdot2^{776-960}<2^{-173}$. Rounding this final normalising factor adds at most $2^{34}\eta$, using the checked bound on $d_b$. The weighted Gaussian factor at the rounded node has error less than $2^{28}\eta$ from the weight, square root, exponential and last division. With $w_iA/m<1$, the error of the weighted Hermite entry before storage is at most
\[
 2^{-173}+(2^{34}+2^{34+28}+2\cdot37^2\cdot2^{13})\eta<2^{-97}.
\]
\end{enumerate}

\subsection*{Summing the independent arrays}
The direct sum error before storing the retained coefficients is less than $3\cdot10^{-20}+5.3\cdot10^{-14}+10^{-12}<1.1\cdot10^{-12}$. All weighted entries and phase components have error below $2^{-90}$ before storage. The new implementation rounds products to nearest, computes one sequence of powers up to $1024$, uses every ordered frequency pair with a nonzero rounded weight, and applies the parity test on export. It checks the bounds on $r_a$ using its own stored coefficients. Thus the argument in Section~\ref{sec:verify-hermite} gives \eqref{eq:verified-CM} and \eqref{weightederr} directly for its arrays $C',M'$.

As an additional check, a comparison on the common integer scale gave
\[
 \norm{C'-\widehat C}_1=\frac{2438029}{2^{60}},\qquad
 \norm{M'-\widehat M}_1=\frac{2250165}{2^{60}}.
\]
Neither estimate of the errors uses this comparison.

\subsection*{Recomputing the bound}
The second programme checks the bounds on the real parts in Section~\ref{finite} by writing each polynomial $\sum_{i=0}^n d_i x^i$ in the Bernstein basis on $[0,1]$. Its $k$th coefficient is $\sum_{i=0}^k d_i\binom{k}{i}/\binom{n}{i}$. The basis functions are nonnegative and sum to one. Whenever the resulting bound is inconclusive, repeated averaging of adjacent coefficients gives the coefficients on the two halves of the interval. The subdivision stops on a subinterval as soon as the absolute values of all the Bernstein coefficients are strictly below the required bound. The programme reports the number of terminal intervals, the maximum depth and the largest of the bounds so obtained.
For the change of basis put $B_{k,n}(x)=\binom nk x^k(1-x)^{n-k}$. Then
\[
 \sum_{k=i}^n\frac{\binom ki}{\binom ni}B_{k,n}(x)
 =x^i\sum_{k=i}^n\binom{n-i}{k-i}x^{k-i}(1-x)^{n-k}=x^i .
\]
For the subdivision, let $b_k$ be the coefficients of $p$ in this basis. Expanding $p(x/2)$ and using $1-x/2=(1-x)+x/2$ gives the new coefficient at $k$ as $2^{-k}\sum_{i=0}^k\binom ki b_i$. This is the first entry after $k$ successive averages of adjacent entries, by Pascal's identity. Applying the same argument to $p(1-x)$ gives the other half, with the order reversed.

We evaluate the polynomial in $P$ with coefficients $\sum_{b\le N-a}C'(a,b)(-z)^b$ by Horner's rule modulo $z^{N+1}$, using exact integers after clearing denominators. For \eqref{mask} we generate the words in \eqref{cut} recursively, keeping their sums according to the number of occurrences of $Y_0$. For the signed term we apply Horner's rule again, this time to the full rows through $B_*-a$, without any truncation in the polynomial multiplications. We convolve the result with $4^{110}z^{220}\chi$ and read off the coefficients of odd degrees $m+220$ for $683\le m\le2933$, compensating for all scale factors. The remaining terms use the full coefficient norms $V_a$, calculated by successive exact polynomial multiplications.
Indeed, the unshifted polynomial in the signed calculation is $\sum_{(a,b)\in\mathcal I}C'(a,b)(-z)^bP^a$. Thus the coefficient after convolution at $m+220$ is $4^{110}\sum_{(a,b)\in\mathcal I}(-1)^b C'(a,b)v_{a,m-b}$. The shift by $220$ accounts for the negative powers of the Laurent polynomial and leaves the parity unchanged.
All these quantities are rational. For the arcsine recurrence we use intervals with endpoints in $10^{-50}\mathbb Z$, rounding outwards at each division. For each $m$ in the tail we add the exact weighted filtered coefficient, enclosed outwards on the same grid, to the weighted arcsine intervals before taking absolute values. All three comparisons at the start of the proof of Theorem~\ref{main} hold with the new arrays. The sum in degrees $3$ through $31$ is less than $10^{-12}$ before the error allowance. With the same allowances as in that proof we again obtain $K_G^{-1}>0.5619247273128$.

\clearpage
\section{Parameters and instructions for verification}\label{data}

All entries in Tables~\ref{params} and~\ref{arcs} are exact. In Table~\ref{arcs} the absolute sum of the integer coefficients is $999999$ in rows $34,35,37$ and $10^6$ in all other rows. In the three exceptional rows the two orthogonal directions of Section~\ref{rounding} supply the missing squared norm $10^{-6}$ on either side.
\begin{table}[!htbp]
\caption{The exact coefficients of $r$ and $\Delta$ in \eqref{sign}.}\label{params}
\centering\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$j$&$\rho_j$&$j$&$\rho_j$&$h$&$\beta_h$\\
\midrule
$0$ & $-1.339493782349993$ & $17$ & $0.095374644454861$ & $1$ & $-0.007169732107749$\\
$1$ & $1.932677567620507$ & $18$ & $-0.018892670014667$ & $2$ & $-0.002481319999998$\\
$2$ & $1.056178700959427$ & $19$ & $-0.061732167186358$ & $3$ & $-0.007730240434011$\\
$3$ & $-1.266797944981128$ & $20$ & $-0.011932851185859$ & $4$ & $0.000244848150313$\\
$4$ & $-0.587882435597304$ & $21$ & $0.009642404656420$ & $5$ & $0.007266127363250$\\
$5$ & $0.328196148574770$ & $22$ & $0.029972635821270$ & $6$ & $-0.000746630146535$\\
$6$ & $0.257851841220126$ & $23$ & $0.006512880558912$ & $7$ & $0.006506679980370$\\
$7$ & $0.092634986429529$ & $24$ & $-0.039504209797518$ & $8$ & $0.000747078738687$\\
$8$ & $-0.107070767940860$ & $25$ & $0.010001561695703$ & $9$ & $0.001130718150440$\\
$9$ & $-0.212931507600328$ & $26$ & $0.044754565485035$ &  & \\
$10$ & $0.050674292034046$ & $27$ & $-0.022658604340336$ &  & \\
$11$ & $0.152785428400892$ & $28$ & $-0.025718844189534$ &  & \\
$12$ & $-0.014617196161454$ & $29$ & $0.047657922390773$ &  & \\
$13$ & $-0.028071516027988$ & $30$ & $0.033638949213949$ &  & \\
$14$ & $-0.019834599226815$ & $31$ & $-0.033988585353651$ &  & \\
$15$ & $-0.072315323392264$ & $32$ & $-0.039633803473717$ &  & \\
$16$ & $0.030942956985683$ & $33$ & $-0.010844646853165$ &  & \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducing the calculation}
The following commands run both checks and compare the results.
\begin{verbatim}
    python3 verify_rounding.py --save-arrays fresh.bin
    python3 replay_grothendieck.py Grothendieck-rounding.tex fresh.bin
\end{verbatim}
The last command reads the parameters from this paper. Both programmes also run separately without arguments. They use Python~3.10 or later with assertions enabled and a GNU C++20 compiler supporting signed $128$-bit integers on a little-endian machine. The second uses the GCC undefined-behaviour sanitiser. The file \texttt{fresh.bin} contains $\widehat C$ in row order, padded with zeros to a rectangle of $682$ rows and $1352$ columns, followed by $\widehat M$, in signed $64$-bit integers with unit $2^{-60}$.

The first four intervals below enclose the finite results of \verify{}. The last encloses the lower bound obtained after all errors have been subtracted, using the unrounded intermediate sums of Section~\ref{finite}.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Interval\\
\midrule
$\widehat c_1$ & $[0.561926710508740,\,0.561926710508741]$\\
$\sum_{m=2}^{681}|\widehat c_m|$ & $[0.000001982439115,\,0.000001982439116]$\\
$\lambda\widehat E$ & $[0.000000000228403,\,0.000000000228404]$\\
$\widehat L$ & $[0.000000000441415,\,0.000000000441416]$\\
Lower bound for $K_G^{-1}$ & $[0.561924727313205,\,0.561924727313206]$\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\begin{table}[!htbp]
\caption{The 67 corrections in \eqref{mixture}. In the last column the entries are the coefficients of $10^6P_\nu$ in degrees $1,3,5,\ldots$, in this order. Omitted trailing entries and all even coefficients are zero.}\label{arcs}
\centering\setlength{\tabcolsep}{4pt}
\fontsize{8}{8.55}\selectfont\renewcommand{\arraystretch}{1.00}
\begin{tabular}{@{}rrl@{}}
\toprule
$\nu$ & $10^{15}\lambda_\nu$ & Coefficients of $10^6P_\nu$\\
\midrule
1 & 49753315008 & \texttt{0 -947760 1 0 0 0 0 35481 0 0 0 0 16758}\\
2 & 62637990054 & \texttt{0 -759458 240542}\\
3 & 9377769062 & \texttt{0 -885994 114005 0 0 0 0 1}\\
4 & 60703952610 & \texttt{165322 -488524 0 0 0 0 -346154}\\
5 & 34628581449 & \texttt{0 -830000 170000}\\
6 & 7451755529 & \texttt{9260 -678992 0 0 0 0 -311748}\\
7 & 37260136516 & \texttt{717382 -199835 0 0 0 0 0 0 0 0 0 0 0 -41640 0 41143}\\
8 & 348725635 & \texttt{114173 0 0 0 0 871329 -14498}\\
9 & 5060331395 & \texttt{279784 -19710 0 0 0 0 0 495318 0 0 0 0 205188}\\
10 & 116670446 & \texttt{80161 0 0 0 0 862581 -57258}\\
11 & 1580612033 & \texttt{0 -935218 64782}\\
12 & 970231738 & \texttt{91734 0 0 0 0 866242 -42024}\\
13 & 21460647 & \texttt{15956 0 0 0 0 8870 0 603764 0 0 0 0 0 -363406 -8004}\\
14 & 2764065195 & \texttt{786716 -170434 0 0 0 0 0 0 0 0 0 0 0 0 0 42850}\\
15 & 118298186 & \texttt{0 0 0 0 0 947712 -36660 0 0 0 0 0 0 0 0 15628}\\
16 & 40426331144 & \texttt{0 -924673 58064 0 0 0 0 17263}\\
17 & 3806406892 & \texttt{0 -965688 0 0 0 0 0 34312}\\
18 & 2854808521 & \texttt{946800 -26217 0 0 0 0 0 0 0 0 0 0 0 0 0 26983}\\
19 & 1059610419 & \texttt{0 -540018 0 0 0 0 -449035 0 0 0 0 0 10947}\\
20 & 14782666959 & \texttt{0 -863973 136027}\\
21 & 31582658 & \texttt{26446 0 0 0 0 893760 -79794}\\
22 & 111715074 & \texttt{0 0 0 0 0 0 -793763 151607 0 0 0 0 54630}\\
23 & 18409534222 & \texttt{0 -787772 212228}\\
24 & 62756400 & \texttt{0 0 0 0 -46959 0 -934355 0 16632 0 0 0 0 0 2054}\\
25 & 27957522 & \texttt{0 0 0 0 0 0 -845720 122457 0 0 0 0 31823}\\
26 & 49495940 & \texttt{16978 0 7173 0 0 0 0 720258 0 0 0 0 0 -245055 -10536}\\
27 & 146412407 & \texttt{0 0 0 0 0 60905 0 822798 0 0 0 0 46039 -70258}\\
28 & 1480151478 & \texttt{519068 -48441 0 0 0 0 0 255752 0 0 0 0 176739}\\
29 & 1295301107 & \texttt{76656 -867308 0 0 0 0 0 0 0 0 0 0 56036}\\
30 & 90118164 & \texttt{31125 -5203 0 0 0 0 -834363 129309}\\
31 & 352427093 & \texttt{0 0 0 0 0 103097 0 824106 -22079 0 0 0 50718}\\
32 & 3007812436 & \texttt{121339 -806121 0 0 0 0 0 0 0 0 0 0 72540}\\
33 & 1028270069 & \texttt{928277 -27781 0 0 0 0 0 0 0 0 0 0 0 0 0 43942}\\
34 & 7403922591 & \texttt{180763 -462716 0 0 0 0 -356520}\\
35 & 953889241 & \texttt{516031 -15105 0 0 0 0 0 242165 0 0 0 0 226698}\\
36 & 368603345 & \texttt{62104 0 0 0 0 868677 -69219}\\
37 & 31117450 & \texttt{15462 0 0 0 0 8330 0 631862 0 0 0 0 0 -336375 -7970}\\
38 & 1412079669 & \texttt{720157 -191994 0 0 0 0 0 0 0 0 0 0 0 -36414 0 51435}\\
39 & 48453231 & \texttt{4535 -5085 0 0 0 0 -833681 136103 0 0 0 0 20596}\\
40 & 46154844 & \texttt{0 0 0 0 0 40077 0 787929 0 0 0 0 23398 -148596}\\
41 & 7486675 & \texttt{15498 0 0 0 0 22946 0 749795 0 0 0 0 0 -211761}\\
42 & 710893037 & \texttt{0 -916263 83737}\\
43 & 2189804587 & \texttt{497379 -15590 0 0 0 0 0 254191 0 0 0 0 232840}\\
44 & 9817118943 & \texttt{0 -979588 0 0 0 0 -15356 5056}\\
45 & 1641997123 & \texttt{272997 -19964 0 0 0 0 0 494648 0 0 0 0 212391}\\
46 & 34988501 & \texttt{11086 0 0 -119 0 50479 0 862257 -58844 0 0 0 17215}\\
47 & 73735704 & \texttt{0 -989920 0 0 0 0 0 4529 -5551}\\
48 & 1508532998 & \texttt{524376 -36004 0 0 0 0 0 240461 0 0 0 0 199159}\\
49 & 49597132 & \texttt{43710 -7383 0 0 0 0 -821320 127587}\\
50 & 56576491 & \texttt{0 0 0 0 0 111074 0 827126 0 0 0 0 40256 -21544}\\
51 & 105890403 & \texttt{0 0 0 0 0 42905 0 804736 0 0 0 0 32684 -119675}\\
52 & 15977092 & \texttt{0 0 22325 0 0 0 -842576 127687 0 7412}\\
53 & 1818978 & \texttt{14305 0 0 -4743 0 38397 0 864627 -67627 0 0 0 10301}\\
54 & 14772863 & \texttt{0 0 0 0 0 11469 0 819824 0 0 0 12807 6467 -149433}\\
55 & 391919115 & \texttt{141744 -768699 0 0 0 0 0 0 0 0 0 0 89557}\\
56 & 261251786 & \texttt{0 -947646 52354}\\
57 & 911725116 & \texttt{106581 -34533 0 0 0 0 -739841 119045}\\
58 & 25475532 & \texttt{0 0 0 0 0 96474 0 830654 -22119 0 0 0 50753}\\
59 & 1053541621 & \texttt{0 -987714 0 0 0 0 0 4574 -7712}\\
60 & 49976713 & \texttt{0 0 0 0 0 0 -832051 136519 0 0 0 0 31430}\\
61 & 10872104 & \texttt{14515 0 100 0 0 6155 0 759822 0 0 0 0 0 -210607 -8801}\\
62 & 3716683 & \texttt{26244 0 0 0 0 884808 -88948}\\
63 & 210457199 & \texttt{91181 -25245 0 0 0 0 -754029 129545}\\
64 & 8556626 & \texttt{13077 0 5136 0 0 0 0 741088 0 0 0 0 0 -228402 -12297}\\
65 & 324320283 & \texttt{9005 -696029 0 0 0 0 -294966}\\
66 & 63569816 & \texttt{0 0 21594 0 0 0 -871555 98732 0 13 -8106}\\
67 & 182252777 & \texttt{0 0 0 0 0 0 -782206 157272 0 0 0 0 60522}\\
\bottomrule
\end{tabular}
\end{table}

\small\noindent\textit{Use of AI.}\enspace
OpenAI's ChatGPT and Codex were used extensively in developing the rounding scheme and the estimates, searching for the parameters, writing and testing both verification programmes, checking the arguments, reviewing the literature and preparing the manuscript. The two calculations use different implementations of common mathematical identities. They were developed in the same AI-assisted project. The proof has not been formally verified.

\end{document}